\documentclass[12pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\PassOptionsToPackage{final}{showkeys}
\PassOptionsToPackage{expansion=false}{microtype}
\PassOptionsToPackage{hidelinks}{hyperref}
\usepackage{blindtext}
\usepackage{mathtools}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{braket}
\usepackage{manfnt}
\usepackage{indentfirst}
\usepackage[notcite,notref]{showkeys}
\usepackage{graphicx}
\usepackage{amsmath,amsthm, amscd, amssymb, amsfonts}
\usepackage{enumitem}
\usepackage[all]{xy}
\usepackage{tikz-cd}
\usepackage{color}
\usepackage{xcolor}
\usepackage{nicefrac}
\usepackage[bottom]{footmisc}
\usepackage{relsize}
\usepackage{latexsym}
\usepackage{hyperref}
\usepackage{comment}
\usepackage{mathrsfs}
\IfFileExists{youngtab.sty}{\usepackage[enableskew]{youngtab}}{}
\usepackage[all]{xy}
\usepackage{empheq}
\usepackage{empheq}
\usepackage{tikz}
\usetikzlibrary{matrix}
\usepackage{combelow}
\IfFileExists{dsfont.sty}{\usepackage{dsfont}}{\providecommand{\mathds}{\mathbb}}
\numberwithin{equation}{section}\theoremstyle{plain}
\definecolor{lightgreen}{HTML}{90EE90}

\excludecomment{verlong}
\includecomment{vershort}
\excludecomment{noncompile}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{thm}[theorem]{Theorem}
\newtheorem{rem}[theorem]{Remark}
\newtheorem{defn}[theorem]{Definition}
\newtheorem{lem}[theorem]{Lemma}%[equation]
\theoremstyle{plain}

\newcommand\numeq[1]%
{\stackrel{\scriptscriptstyle(\mkern-1.5mu#1\mkern-1.5mu)}{=}}

\newcounter{relctr} %% <- counter for relations
\everydisplay\expandafter{\the\everydisplay\setcounter{relctr}{0}} %% <- reset every eq

\AtBeginDocument{} %% <- store original definition

\DeclareMathOperator{\id}{id}

\DeclareMathOperator{\ev}{ev}

\DeclareMathOperator{\rank}{{rank}}

\DeclareMathOperator{\ad}{\mathsf{ad}}

\newcommand{\ncm}{\newcommand}

\newcommand{\ebl}{\end{thebibliography}}
\newcommand{\bbl}{\begin{thebibliography}}

\newcommand{\blam}{\Lam}

\newcommand{\bt}{\begin{thm}}
\newcommand{\bdef}{\begin{defn}}
\newcommand{\edf}{\end{defn}}
\newcommand{\et}{\end{thm}}
\newcommand{\bc}{\begin{corollary}}
\newcommand{\bl}{\begin{lem}}
\newcommand{\el}{\end{lem}}
\newcommand{\bpf}{\begin{proof}}
\newcommand{\epf}{\end{proof}}
\newcommand{\ec}{\end{corollary}}

\newcommand{\er}{\end{rem}}
\newcommand{\br}{\begin{rem}}
\newcommand{\bp}{\begin{proposition}}
\newcommand{\ep}{\end{proposition}}
\newcommand{\bd}{\begin{document}}
\newcommand{\ed}{\end{document}}
\newcommand{\beq}{\begin{equation}}
\newcommand{\beqn}{\begin{equation*}}
\newcommand{\eeq}{\end{equation}}
\newcommand{\eeqn}{\end{equation*}}
\newcommand{\bea}{\begin{eqnarray}}
\newcommand{\eea}{\end{eqnarray}}
\newcommand{\beanon}{\begin{eqnarray*}}
\newcommand{\eeanon}{\end{eqnarray*}}\newcommand{\ek}{\eps|_K}\newcommand{\diez}{\#}
\newcommand{\bwt}{\bowtie}
\newcommand{\cC}{\mtc{C}}
\newcommand{\cX}{\mtc{X}}
\newcommand{\wt}{\widetilde}
\newcommand{\sg}{\sigma}
\newcommand{\Rep}{\mathrm{Rep}}
\newcommand{\X}{\mathcal{X}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\HKer}{\mtr{HKer}}
\newcommand{\LKER}{\mtr{LKer}}
\newcommand{\aad}{\mtr{ad}}
\newcommand{\mbf}{\mathbb F}
\newcommand{\Dr}{\mtr{D}}
\newcommand{\cD}{{\mathcal{D}}}\newcommand{\cd}{{\mathcal{D}}}\newcommand{\ce}{{\mathcal{E}}}
\newcommand{\G}{\mathcal{G}}
\newcommand{\Dc}{\mtc{D}}
\newcommand{\E}{\mtc{E}}
\newcommand{\Vc}{\mathsf{Vec}}
\newcommand{\cK}{\mtc{K}}
\newcommand{\cM}{\mtc{M}}
\newcommand{\cE}{\mtc{E}}
\newcommand{\cS}{\mtc{S}}
\newcommand{\cop}{\mtr{cop}}
\newcommand{\op}{\mtr{op}}
\newcommand{\chr}{character }\newcommand{\ck}{\mtc{K}}
\newcommand{\bw}{\bwt}
\newcommand{\hker}{\mtr{HKer}}
\newcommand{\bxt}{\boxtimes}%\newcommand{\cd}{\cD}
\newcommand{\blue}{\textcolor[rgb]{.00, .00, 1.00}}
\newcommand{\red}{\textcolor[rgb]{1.00, .00, .00}}
\newcommand{\green}{\textcolor[rgb]{.50, 0.20, .90}}
\newcommand{\bne}{\begin{enumerate}}
\newcommand{\ene}{\end{enumerate}}
\newcommand{\lker}{\mtr{LKer}}
\newcommand{\md}{\medbreak}
\newcommand{\rep}{\Rep}\newcommand{\ind}{\mtr{ind}}
\newcommand{\mdn}{\md\noindent}
\newcommand{\dd}{$}
\newcommand{\up}{^}
\newcommand{\rad}{\mtr{rad}}
\newcommand\bS{\mathbf{S}}
\newcommand\QQ{{\mathbb Q}} 
\newcommand\RR{{\mathbb R}} 
\newcommand\CC{{\mathbb C}} 
\newcommand\FF{{\mathbb F}}
\newcommand\htimes{\,\widehat\otimes\,}
\newcommand\pib{\overline{\pi}}  
\newcommand\C{\mathcal{C}}
\newcommand\groth{{G_0(A)}}
\newcommand\xx{\mathbf{x}}
\newcommand\sss{\mathbf{s}}
\newcommand\ppp{\mathbf{p}}
\newcommand\nnn{\mathbf{n}}
\newcommand\GG{\mathbf{G}}
\newcommand\NN{\mathbb{N}}
\newcommand{\bdelta}{\Delta}
\newcommand{\bann}{\mtr{Ann}}
\newcommand{\coh}{{\rm H}}
\newcommand{\exx}{\mtr{End}}
\newcommand{\HH}{{\rm HH}}
\newcommand{\ra}{\rightarrow}
\newcommand{\codim}{{\rm codim}}
\newcommand{\Wedge}{\textstyle\bigwedge}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\M}{\mathcal M}
\newcommand{\ot}{\otimes}
\newcommand{\co}{\mathcal O}
\newcommand{\xra}{\xrightarrow}
\newcommand{\mtc}{\mathcal}
\newcommand{\cs}{\mtc S}
\newcommand{\onh}{On the other hand}
\newcommand{\lam}{\lambda}
\newcommand{\lb}{\label}
\newcommand{\Lam}{\Lambda}
\newcommand{\lbd}{\Lambda}
\newcommand{\ann}{\mtr{Ann}}
\newcommand{\sig}{\sigma}
\newcommand{\al}{\alpha}
\newcommand{\eps}{\epsilon}
\newcommand{\en}{\end}
\newcommand{\wte}{{\widehta{E}}}
\newcommand{\rest}{\mtr{Res}}
\newcommand{\sub}{\subsection}
\newcommand{\mc}{\mathcal}
\newcommand{\D}{\Delta}
\newcommand{\teta}{\theta}
\newcommand{\nhs}{normal Hopf subalgebra}
\newcommand{\ul}{\underline}
\newcommand{\mr}{\mathrm}
\newcommand{\rh}{\rightharpoonup}
\newcommand{\lh}{\leftharpoonup}
\newcommand{\whb}{{\widehat{(H, \mtc B)}}}%{{(H^*, \widehat{\mtc B})}}
\newcommand{\hb}{{(H, \mtc B)}}
\newcommand{\fjss}{F^j_{ss}}
\newcommand{\csujss}{\mtr{C}^j_{ss}}
\newcommand{\csujts}{\mtr{C}^j_{ts}}
\newcommand{\sprime}{{s'}}
\newcommand{\pt}{{\mathsf{pt}}}
\newcommand{\pif}{\pi_f}
\newcommand{\B}{\mtc{B}}
\newcommand{\fjts}{F^j_{ts}}
\newcommand{\iotal}{\iota_{\mthl}}
\newtheorem{exmp}{Example}[section]
\newcommand{\hmcd}{{\hm_\cd}}
\newcommand{\csuj}{\csu^j}
\newcommand{\mujst}{\mu^j_{st}}
\newcommand{\mukuv}{\mu^k_{uv}}
\newcommand{\mujpsptp}{\mu^{j'}_{s't'}}
\newcommand{\cjst}{\csu^j_{st}}
\newcommand{\cjts}{\csu^j_{ts}}
\newcommand{\cjpsptp}{\csu^{j'}_{s't'}}
\newcommand{\cjptpsp}{\csu^{j'}_{t's'}}
\newcommand{\ncjst}{\frac{\cjst}{\dim(\cc_j)}}
\newcommand{\ncjts}{\frac{\cjts}{\dim(\cc_j)}}
\newcommand{\ncjpsptp}{\frac{\cjpsptp}{\dim(\cc_{j'})}}
\newcommand{\ncjptpsp}{\frac{\cjptpsp}{\dim(\cc_{j'})}}
\newcommand{\lu}{\mtc L(\unu)}
\newcommand{\lmod}{L-\mtr{mod}}
\newcommand{\rex}{\mtr{Rex}}
\newcommand{\resml}{\mtr{res}^A_L}
\newcommand{\cbt}{\;\underline{{\cdot}}\;}
\newcommand{\acm}{{A_{\cm}}}
\newcommand{\cfm}{\cf(\cm)}
\newcommand{\res}{{\mtr{Res}}}
\newcommand{\repk}{{\rep(K)}}
\newcommand{\resra}{{\res^{\mtr{ra}}}}
\newcommand{\rha}{{\mtr{\ra}}}
\newcommand{\epsul}{\eps_L}%{\epsu|_L}
\newcommand{\epsm}{\eps_M}
\newcommand{\acml}{(\al^c_M)|_L}
\newcommand{\idm}{\id_M}
\newcommand{\idl}{\id_L}
\newcommand{\deltau}{\delta_{\unu}}
\newcommand{\ptr}{\mtr{ptr}}
\newcommand{\zom}{{Z(M)}}
\newcommand{\csl}{{\cs_L}}
\newcommand{\ztmn}{{Z^{(2)}(M,N)}}
\newcommand{\bfastar}{\bfa^*}
\newcommand{\zu}{{Z(\unu)}}
\newcommand{\di}{d_i}
\newcommand{\ccro}{{\cc^{\rho}}}
\newcommand{\ccpj}{{\cc^{(j)}}}
\newcommand{\cfa}{\rc}%{\mtr{CF}(A)}
\newcommand{\cflo}{\cf(L_1)}
\newcommand{\cfltw}{\cf(L_2)}
\newcommand{\fjst}{F^{j}_{st}}
\newcommand{\ccpsj}{{\cc^{(j)}_s}}
\newcommand{\ccpsro}{{\cc^{\ro}_s}}
\newcommand{\ccpjs}{\ccpsj}
\newcommand{\ccjps}{\ccpsj}
\newcommand{\ccjsp}{\ccpsj}
\newcommand{\tfjst}{\widetilde{\fjst}}
\newcommand{\lj}{\mtc L_j}
\newcommand{\mtmj}{\mtc M_j}
\newcommand{\tfjpsptp}{{\widetilde{F^{j'}_{s't'}}}}
\newcommand{\tfjstp}{{\widetilde{F^{j}_{st'}}}}
\newcommand{\enxczcca}{{\enx_\czcc(A)}}
\newcommand{\ccjpt}{\cc^{(j)}_t}
\newcommand{\ccpjt}{\cc^{(j)}_t}
\newcommand{\sumjtomst}{\sum_{j\in \mtc J}\;\sum_{s,t\in \mtmj}}
\newcommand{\fjpsptp}{{F^{j'}_{s't'}}}
\newcommand{\fjstp}{{F^{j}_{st'}}}
\newcommand{\alijst}{{\al(i)^j_{st}}}
\newcommand{\csujst}{\csu^j_{st}}
\newcommand{\st}{_{st}}
\newcommand{\mtha}{\mathbb A}
\newcommand{\bcl}{\bar{\mtr{CE}}(L)}
\newcommand{\jcd}{{\mtc J_{\cd}}}
\newcommand{\jce}{{\mtc J_{\ce}}}
\newcommand{\ls}{{(L, S)}}
\newcommand{\jtwo}{j_{2}}
\newcommand{\hmda}{\hm_{D(A)}}
\newcommand{\uwha}{\uw_\lsh^A}
\newcommand{\mci}{{\mtc I}}
\newcommand{\irrda}{\irr(D(A))}
\newcommand{\lsg}{{L(g)}}
\newcommand{\lsh}{{L(h)}}
\newcommand{\dimkm}{\dimk(M)}
\newcommand{\lsm}{{L(m)}}
\newcommand{\phia}{\phi(A)}
\newcommand{\jcl}{\mtc J_L}
\newcommand{\kastar}{{K(A^*)}}
\newcommand{\cajojtw}{\ca(j_1, j_2)}
\newcommand{\mtcj}{\mtc J}
\newcommand{\cbjojtw}{\ccb(j_1, j_2)}
\newcommand{\nioitw}{N^i_{\io, \itw}}
\newcommand{\barcmio}{{\bar C}_{m(\io)}}
\newcommand{\barcmitw}{{\bar C}_{m(\itw)}}
\newcommand{\alio}{\al_{ _\io}}
\newcommand{\ali}{\al_{ _i}}
\newcommand{\alitw}{\al_{ _\itw}}
\newcommand{\barci}{\bar C_{i}}
\newcommand{\barcmi}{\bar C_{m(i)}}
\newcommand{\mio}{m(\io)}
\newcommand{\mitw}{m(\itw)}
\newcommand{\ccmio}{\cc^{m(\io)}}
\newcommand{\ccmi}{{\cc^{M(i)}}}
\newcommand{\ccmj}{\cc^{m(j)}}
\newcommand{\ccmitw}{\cc^{m(\itw)}}
\newcommand{\ccjo}{\cc^{\jo}}
\newcommand{\ccjtw}{\cc^{\jtw}}
\newcommand{\nkij}{{N^k_{ij}}}
\newcommand{\cscm}{\cs_\cm}
\newcommand{\wloge}{without loss of generality }
\newcommand{\barzmu}{ \barz_{\cm}(\unu)}
\newcommand{\reg}{\mtr{Reg}}
\newcommand{\barzrm}{ \barz_{\cm}}
\newcommand{\esuv}{F^s_{uv}}
\newcommand{\esvu}{F^s_{vu}}
\newcommand{\esuu}{F^s_{uu}}
\newcommand{\esvv}{F^s_{vv}}
\newcommand{\tildef}{\tilde F}
\newcommand{\ovl}{\overline}
\newcommand{\sccj}{{|\cc^j|}}
\newcommand{\ccl}{\cc^l}
\newcommand{\cck}{\cc^k}
\newcommand{\ccp}{{\cz_2(\cc)}}%{{\cc'}}
\newcommand{\gr}{\mtr{Gr}}
\newcommand{\mtlsum}{\mathlarger{\sum}}
\newcommand{\whag}{{\widehat{(a, \gamma)}}}
\newcommand{\grcc}{\gr(\cc)}
\newcommand{\sumstom}{\sum_{s=0}^m}
\newcommand{\barcr}{\bar C_r}
\newcommand{\barcl}{\bar C_l}
\newcommand{\barcj}{\bar C_j}
\newcommand{\barck}{\bar C_k}
\newcommand{\io}{{i_1}}
\newcommand{\itw}{{i_2}}
\newcommand{\jo}{{j_1}}
\newcommand{\jtw}{{j_2}}
\newcommand{\barcjo}{\bar C_{j_1}}
\newcommand{\barcjtw}{\bar C_{j_2}} 
\newcommand{\chitw}{\chi_{\itw}}
\newcommand{\xitw}{x_{ _{\itw}}}
\newcommand{\mi}{{M(i)}}
\newcommand{\chio}{\ch_{\io}}
\newcommand{\xio}{x_{ _{\io}}}
\newcommand{\phibr}{\phi_{\bar R}}
\newcommand{\jc}{{\mtc J}^{c}}
\newcommand{\cvi}{C_{V_i}}
\newcommand{\tausg}{{\tau_{ _\sg}}}
\newcommand{\cdl}{\cd_L}
\newcommand{\cfl}{\overline{\mtr{CF}}(L)}
\newcommand{\cel}{\overline{\mtr{CE}}(L)}
\newcommand{\mtcfj}{\mtc F_j}
\newcommand{\jl}{\mtc J_L}
\newcommand{\resal}{\mtr{Res}_L}
\newcommand{\lamcdl}{\lam_{\cdl}}
\newcommand{\mmj}{\mtc M_L}
\newcommand{\zim}{\{0,\dots , m\}}
\newcommand{\zir}{\{0,\dots , r\}}
\newcommand{\cdm}{\cd_M}
\newcommand{\cdn}{\cd_N}
\newcommand{\jm}{\mtc J_M}
\newcommand{\resalfj}{\resal(F_j)}
\newcommand{\zh}{\mtc Z(H)}
\newcommand{\enxcza}{\enx_{\czcc}(A)}
\newcommand{\bcj}{\bar C_j}
\newcommand{\bpcj}{\bar C'_j}
\newcommand{\lamcdm}{\lam_{\cd_M}}
\newcommand{\lamcdn}{\lam_{\cd_N}}
\newcommand{\ena}{\enx_\czcc(A)}
\newcommand{\sumutom}{{\sum_{u=0}^m}}
\newcommand{\mti}{\mtc I}
\newcommand{\svec}{\mtr{sVec}}
\newcommand{\irrcc}{{\irr(\cc)}}
\newcommand{\irrcd}{{\irr(\cd)}}
\newcommand{\cocd}{\co(\cd)}
\newcommand{\cocc}{\co(\cc)}
\newcommand{\sgst}{\sg^{\mtr{st}}}
\newcommand{\sgstzv}{\sg^{\mtr{st}}_{Z(V), -}}
\newcommand{\dltv}{\delta_V}
\newcommand{\bdlt}{{\bar{\delta}}}
\newcommand{\bpivx}{\bar{\pi}_{V;\;X}}
\newcommand{\bpimx}{\bar{\pi}_{M;\;X}}
\newcommand{\bpinx}{\bar{\pi}_{N;\;X}}
\newcommand{\bpi}{\bar{\pi}}
\newcommand{\mtj}{\mtc J}
\newcommand{\mtjcd}{\mtj_{\cd}}
\newcommand{\lag}{\langle}
\newcommand{\rag}{\rangle}
\newcommand{\dvx}{\delta_{V, X}}
\newcommand{\evx}{{\ev_X}}
\newcommand{\barzw}{{\barz(W)}}
\newcommand{\bphi}{\bar{\phi}}
\newcommand{\zcat}{Z_{\mtr{cat}}}
\newcommand{\repdh}{\rep(D(H)}
\newcommand{\rrange}{R()}
\newcommand{\lrange}{L()}
\newcommand{\dimkh}{\dimk(H)}
\newcommand{\reph}{\rep_{\kk}(H)}
\newcommand{\omg}{\Omega}
\newcommand{\hdl}{\hat{\mtc D}_L}
\newcommand{\phiro}{{\phi_\ro}}
\newcommand{\tev}{\tilde{ev}}
\newcommand{\betai}{\beta^{-1}}
\newcommand{\alphai}{\alpha^{-1}}
\newcommand{\uu}{{(1,1)}}
\newcommand{\tu}{{(2,1)}}
\newcommand{\td}{{(2,2)}}
\newcommand{\ud}{{(1,2)}}
\newcommand{\dtwo}{{(2)}}
\newcommand{\bara}{{\bar{A}}}
\newcommand{\minu}{{(-1)}}
\newcommand{\zero}{{(0)}}
\newcommand{\fic}{F_i^c}
\newcommand{\chc}{\ch^c}
\newcommand{\barga}{\bar G(A)}
\newcommand{\repa}{\rep(A)}
\newcommand{\repaad}{\rep(A)_{\mtr{ad}}}
\newcommand{\repbad}{\rep(B)_{\mtr{ad}}}
\newcommand{\repb}{\rep(B)}
\newcommand{\rp}{\rep}
\newcommand{\sx}{{z_X}}
\newcommand{\cmhhh}{_H\cm_H^H}
\newcommand{\cmhh}{_H\cm_H}
\newcommand{\hot}{\hat{\ot}}
\newcommand{\bars}{\bar S}
\newcommand{\cmh}{_H\cm}
\newcommand{\phiu}{\phi_1}
\newcommand{\bphiu}{\bar{\phi}_1}
\newcommand{\phit}{\phi_2}
\newcommand{\bphit}{\bar{\phi}_2}
\newcommand{\phitr}{\phi_3}
\newcommand{\bphitr}{\bar{\phi}_3}
\newcommand{\qur}{q_1^{\mtr{R}}}
\newcommand{\qtwor}{q_2^{\mtr{R}}}
\newcommand{\coih}{{\mtr{co} \; H}}
\newcommand{\qhb}{\text{quasi-Hopf bimodules}\;}
\newcommand{\qtwol}{q_2^{\mtr L}}
\newcommand{\qul}{q_1^{\mtr L}}
\newcommand{\hcmhh}{\;^H_H\cm_H}
\newcommand{\rphi}{{\;_R\phi}}
\newcommand{\tblam}{{\tilde{\blam}}}
\newcommand{\sgi}{\sigma(i)}
\newcommand{\ccrbz}{\ccr^{\barz}}
\newcommand{\mtl}{{  \mtc L}}
\newcommand{\mtlu}{{  \mtc L}(\unu)}
\newcommand{\piuy}{\pi_{\unu, Y}}
\newcommand{\piux}{\pi_{\unu, X}}
\newcommand{\iuy}{\iota_{\unu, Y}}
\newcommand{\iux}{\iota_{\unu, X}}
\newcommand{\rhom}{\rho_M}
\newcommand{\z}{{  Z}}
\newcommand{\czx}{\cz(X)}
\newcommand{\czm}{\z(M)}
\newcommand{\czv}{\cz(V)}
\newcommand{\zm}{\cz(M)}
\newcommand{\pivx}{\pi_{V;\;X}}
\newcommand{\barza}{\barz(A)}
\newcommand{\hra}{\hookrightarrow}
\newcommand{\barj}{\mathbf J}
\newcommand{\mul}{\mu_{\barzm}^l}
\newcommand{\mur}{\mu_{\barzm}^r}
\newcommand{\chofm}{\ch_M}
\newcommand{\pium}{\pi_{\unu, M}}
\newcommand{\prc}{\perp^{\mtr{proj}}}
\newcommand{\wrt}{with respect to\;}
\newcommand{\fpas}{\frac{p_s}{a_s} }
\newcommand{\sgs}{{\sigma(s)}}
\newcommand{\ccsgs}{\cc_{\sgs}}
\newcommand{\cu}{\mtc U}
\newcommand{\czzcc}{\cz(\czcc)}
\newcommand{\tf}{{\widetilde{F}}}

\newcommand{\cci}{\cc^i}
\newcommand{\cfzcc}{{\cf(\czcc)}}
\newcommand{\czccad}{{\czcc_{\ad}}}
\newcommand{\vsk}{\vskip 0.15cm \noindent}
\newcommand{\ccj}{\cc^j}
\newcommand{\chad}{\ch_{\ad}}
\newcommand{\sumstor}{\sum_{s=0}^r}

\newcommand{\ccs}{\cc^s}
\newcommand{\cct}{\cc^t}
\newcommand{\ircc}{\irr(\cc)}
\newcommand{\ccsuu}{\ccs_{uu}}
\newcommand{\lamad}{\lam_{\ad}}
\newcommand{\regcc}{R_\cc}
\newcommand{\gch}{G_{\ch}}
\newcommand{\gmu}{G_\mu}
\newcommand{\mus}{\mu_s}
\newcommand{\gze}{G_0}
\newcommand{\chun}{\ch(1)}
\newcommand{\pkjojtw}{{\wpp_k(\jo, \jtw)}}
\newcommand{\pccj}{p_{\cc^j}}
\newcommand{\wtpccj}{\widetilde{\pccj}}
\newcommand{\bxd}{\boxed}
\newcommand{\incl}{\hookrightarrow}
\newcommand{\lha}{^A\lh}
\newcommand{\fbx}{\fbox}
\newcommand{\tsig}{\tilde\sigma}
\newcommand{\mir}{{\mtr{mir}}}
\newcommand{\wtl}{\widetilde}
\newcommand{\forg}{\mtr{Forg}}
\newcommand{\barh}{\underline H}
\newcommand{\alx}{\al_X}
\newcommand{\barhx}{\barh(X, X)}
\newcommand{\barcx}{\barc(X, X)}
\newcommand{\czcm}{\cz(\cc^*_\cm)}
\newcommand{\cstrm}{\cc^*_\cm}
\newcommand{\apk}{A//K}
\newcommand{\stc}{^{*\cop}}
\newcommand{\ka}{\mtr{K}(A)}
\newcommand{\xij}{x_{ij}}
\newcommand{\xii}{x_{ii}}
\newcommand{\barg}{{  \overline{G}}}
\newcommand{\vect}{\mtr{Vec}}
\newcommand{\jcdu}{J_{\cd}(\unu)}
\newcommand{\sent}{\mapsto}
\newcommand{\xj}{X_j}
\newcommand{\mui}{\mu_i}\newcommand{\muj}{\mu_j}
\newcommand{\kercc}{{\ker_{\cc}}}
\newcommand{\kerzcc}{{\ker_{\czcc}}}
\newcommand{\lkercc}{\lker_\cc}
\newcommand{\lkercci}{\lker_\cc(X_i)}
\newcommand{\tildefj}{\tilde{F}_j}
\newcommand{\fstar}{F_*}
\newcommand{\bargcc}{\barg(\cc)}
\newcommand{\kcc}{\mtr{K}(\cc)}
\newcommand{\sgpi}{\sg_\pi}
\newcommand{\barzx}{\barz(X)}
\newcommand{\ccrm}{\ccr_M}
\newcommand{\ccrn}{\ccr_M}
\newcommand{\barc}{{{ \ul{ \cc}}}}
\newcommand{\hmc}{\hm_\cc}
\newcommand{\rdx}{^*X}
\newcommand{\excl}{\blue{\bf !!!!!!!}}
\newcommand{\gs}{\mapsto}
\newcommand{\gos}{\mapsto}
\newcommand{\barzmn}{\barz(M\ot N)}
\newcommand{\hkw}{\hookrightarrow}
\newcommand{\qst}{q_*}
\newcommand{\qust}{q^*}\newcommand{\cec}{\mtr{  CE}(\cc)}
\newcommand{\ced}{\mtr{  CE}(\cd)}
\newcommand{\barzd}{\barz_{\cd\hookrightarrow \cc}}%{\barz_\cd}
\newcommand{\bll}{\blue}
\newcommand{\ovr}{\overline}
\newcommand{\pp}{\perp}
\newcommand{\dw}{\downarrow}
\newcommand{\uw}{\uparrow}
\newcommand{\dlt}{\delta}
\newcommand{\nono}{\nonumber}
\newcommand{\ch}{\chi}
\newcommand{\mtr}{\mathrm}
\newcommand{\pap}{\bowtie}
\newcommand{{\ipr}}{i'}
\newcommand{\tcs}{\text}
\newcommand{\mbb}{\mathbb B}
\newcommand{\vs}{\mathbb V}%{\mathrm{Supp}}
\newcommand{\sth}{suppose that\;}
\newcommand{\itm}{\item}
\newcommand{\dbd}{$$}
\newcommand{\mol}{\mtr{mod}}
\newcommand{\ro}{\rho}
\newcommand{\irr}{\mathrm{Irr}}
\newcommand{\mbc}{\mathbb C}
\newcommand{\mbs}{\mathbb S}
\newcommand{\mbz}{\mathbb Z}
\newcommand{\ct}{\mtc T}%group action
\newcommand{\jct}{\mathrm{t}}%\rho\mathrm{J}
\newcommand{\sm}{\setminus}
\newcommand{\epl}{^{+}}
\newcommand{\sbsq}{\subseteq}
\newcommand{\sbs}{\subset}
\newcommand{\cco}{\mtr{co}}
\newcommand{\cz}{\mathcal{Z}}
\newcommand{\dual}{^{*}}
\newcommand{\Gm}{\Gamma}
\newcommand{\cY}{\mtc{Y}}
\newcommand\ZZ{{\mathbb Z}} 
\newcommand{\bab}{\color{DarkOrchid}{}}
\newcommand{\eab}{\normalcolor{}}
\newcommand{\subs}{\subsection}
\newcommand{\cv}{\mtc{V}}
\newcommand{\grn}{\green}
\newcommand{\dt}{\delta}
\newcommand{\ccf}{\mathrm{ {CF}(\cc)}}
\newcommand{\cce}{\mathrm{ {CE}(\cc)}}
\newcommand{\cecc}{\mathrm{ {CE}(\cc)}}
\newcommand{\cecd}{\mathrm{ {CE}(\cd)}}
\newcommand{\kk}{\Bbbk}
\newcommand{\otL}{\ot_{L}}
\newcommand{\otl}{\ot_{L}}
\newcommand{\unpsi}{1_{\psi}}
\newcommand{\epsi}{e_{\psi}}
\newcommand{\ephi}{e_{\phi}}
\newcommand{\ech}{e_{\ch}}
\newcommand{\nleftcid}{\text{left normal  coideal subalgebra}}
\newcommand{\dimL}{\dim_{\kk}L}
\newcommand{\cl}{\mtc L}
\newcommand{\mj}{\mtc J}
\newcommand{\tl}{\tilde L}
\newcommand{\tL}{\tilde L}
\newcommand{\tpsi}{\tilde(\psi)}
\newcommand{\tmx}{\tilde{\mtc X}}
\newcommand{\zlh}{\mathrm{ZL}}
\newcommand{\ba}{\mathrm A}
\newcommand{\bv}{\mathrm V}
\newcommand{\zhopf}{\mtc{Z}_{\mtr{Hopf}}}
\newcommand{\lstar}{L^{*}}
\newcommand{\ldstar}{L^{}}
\newcommand{\mstar}{M^{*}}
\newcommand{\mdstar}{M^{}}
\newcommand{\lkera}{\lker_{A}}
\newcommand{\mdprime}{M''}
\newcommand{\ldprime}{L''}
\newcommand{\cm}{\mtc M}
\newcommand{\ccm}{\mathcal M}
\newcommand{\cn}{\mathcal N}
\newcommand{\ccn}{\mathcal N}
\newcommand{\cca}{\ca}
\newcommand{\ih}{\underline{\mtr{Hom}}}
\newcommand{\cih}{\underline{\mtr{coHom}}}
\newcommand{\hm}{\mtr{ {Hom}}}
\newcommand{\cov}{\mtr{coev}}
\newcommand{\rora}{\rho^{\mtr{ra}}}
\newcommand{\rola}{\rho^{\mtr{la}}}
\newcommand{\cx}{\mtc X}
\newcommand{\cZ}{\cz}
\newcommand{\ca}{\cA}
\newcommand{\stat}{\noindent}
\newcommand{\bfa}{{\bf A}}
\newcommand{\barzu}{{\bar {  Z}(\unu)}}
\newcommand{\idx}{\id_X}
\newcommand{\lprime}{L'}
\newcommand{\mprime}{M'}
\newcommand{\nat}{ \mtr{{  Nat}}}
\newcommand{\ft}{\mtc F_\lam}
\newcommand{\rhau}{\rightharpoonup}
\newcommand{\lhau}{\leftharpoonup}
\newcommand{\cf}{\mathrm{ {CF}}}
\newcommand{\cfc}{\mathrm{{CF}}(\cc)}
\newcommand{\csu}{\overline{\mathfrak{  C}}}
\newcommand{\cfcc}{{\mathrm{CF}(\cc)}}%{\rc}%
\newcommand{\catfcc}{{\mathrm{ {CF}}(\cc)}}
\newcommand{\cfcd}{{\mathrm{CF}(\cd)}}
\newcommand{\cfd}{\mathrm{CF}(\cd)}
\newcommand{\czcc}{{\cz(\cc)}}
\newcommand{\czcd}{{\cz(\cd)}}
\newcommand{\czt}{{\cz(\cz(\cc))}}
\newcommand{\rev}{\mtr{rev}}
\newcommand{\enx}{\mtr{  End}}
\newcommand{\runu}{R(\unu)}
\newcommand{\bdfn}{\bn{defn}}
\newcommand{\edfn}{\end{defn}}
\newcommand{\deltax}{\delta_X}
\newcommand{\deltav}{\delta_V}
\newcommand{\repcca}{\rep_\cc(A)}
\newcommand{\xotay}{X \ot_A Y}
\newcommand{\xoty}{X \ot Y}
\newcommand{\votw}{V \ot W}
\newcommand{\votaw}{V \ot_A W}
\newcommand{\dimax}{\dim_AX}
\newcommand{\dimccx}{\dim_\cc(X)}
\newcommand{\dimcca}{\dim_\cc(A)}
\newcommand{\dimccv}{\dim_\cc(V)}
\newcommand{\dima}{\dim_A}
\newcommand{\biga}{A}
\newcommand{\comp}{\mathbb C}
\newcommand{\tehtaa}{\theta_A}
\newcommand{\tetaa}{\theta_A}
\newcommand{\ida}{\id_A}
\newcommand{\hma}{\hm_A}
\newcommand{\hmcc}{\hm_\cc}
\newcommand{\fv}{F(V)}
\newcommand{\fw}{F(W)}
\newcommand{\ota}{\ot_A}
\newcommand{\repza}{\rep_\cc^0(A)}
\newcommand{\epsa}{\eps_A}
\newcommand{\bndefn}{\bn{defn}}
\newcommand{\edefn}{\end{defn}}
\newcommand{\bdefn}{\bn{defn}}
\newcommand{\vld}{V^{*}}
\newcommand{\vldd}{V^{}}
\newcommand{\xld}{X^{*}}
\newcommand{\xldd}{X^{}}
\newcommand{\yld}{Y^{*}}
\newcommand{\yldd}{Y^{}}
\newcommand{\aldu}{A^{*}}
\newcommand{\aldd}{A^{}}
\newcommand{\ia}{\mtr{i}_A}
\newcommand{\aota}{A\ot A}
\newcommand{\idv}{\id_V}
\newcommand{\ld}{^*}
\newcommand{\repg}{\rep(G)}
\newcommand{\thetav}{\theta_V}
\newcommand{\tta}{\theta_A}
\newcommand{\muv}{\mu_V}
\newcommand{\muw}{\mu_W}
\newcommand{\dimcc}{\dim \cc}
\newcommand{\chii}{\chi_i}
\newcommand{\chistar}{\ch_{i^*}}
\newcommand{\chj}{\ch_j}
\newcommand{\chm}{\ch_m}
\newcommand{\chn}{\ch_n}
\newcommand{\dimvi}{\dim(V_i)}%{d(V_i)}%
\newcommand{\mtcd}{Q}%{\mtc D}
\newcommand{\mtca}{\mtc A}
\newcommand{\lamcd}{\lam_\cd}
\newcommand{\laml}{\lam_L}
\newcommand{\apm}{A//M}
\newcommand{\apl}{A//L}
\newcommand{\repapm}{\rep(\apm)}
\newcommand{\repapl}{\rep(\apl)}
\newcommand{\dimvj}{\dim(V_j)}%{d(V_j)}
\newcommand{\dvi}{\dim(V_i)}
\newcommand{\dvj}{\dim(V_j)}
\newcommand{\sumjtom}{\sum_{j=0}^m}
\newcommand{\sumitom}{\sum_{i=0}^m}
\newcommand{\sij}{s_{ij}}
\newcommand{\sji}{s_{ji}}
\newcommand{\dxj}{d_j}
\newcommand{\dxi}{\di }
\newcommand{\dimka}{\dim_{\kk}(A)}
\newcommand{\dimk}{\dim_{\kk}}
\newcommand{\blaml}{\blam_L}
\newcommand{\sumjtor}{\sum_{j=0}^r}
\newcommand{\dimkl}{\dim_{\kk}(L)}
\newcommand{\mtcjl}{\mtc J_L}
\newcommand{\vota}{ V\ot A}
\newcommand{\vi}{V_i}
\newcommand{\vj}{V_j}
\newcommand{\dimcd}{\dim(\cd)}
\newcommand{\alij}{{\al_{ _{ij}}}}
\newcommand{\alji}{{\al_{ _{ji}}}}
\newcommand{\rcc}{{r_{ _{\cc}}}}
\newcommand{\rcd}{{r_{ _{\cd}}}}
\newcommand{\clsx}{[X]}
\newcommand{\clsy}{[Y]}
\newcommand{\clsz}{[Z]}
\newcommand{\rcdp}{r_{\cd'}}
\newcommand{\sumjtorp}{\sum_{j=0}^{r'}}
\newcommand{\aljm}{{\al_{ _{jm}}}}
\newcommand{\aljn}{{\al_{ _{jn}}}}
\newcommand{\sjm}{s_{jm}}
\newcommand{\smj}{s_{mj}}
\newcommand{\snj}{s_{nj}}
\newcommand{\betaij}{\beta_{ _{ij}}}
\newcommand{\betaji}{\beta_{ _{ji}}}
\newcommand{\gammaij}{\gamma_{ _{ij}}}
\newcommand{\gammaji}{\gamma_{ _{ji}}}
\newcommand{\ip}{{i'}}
\newcommand{\sumjtoprp}{\sum_{j=0}^{r'}}
\newcommand{\sumjtopr}{\sum_{j=0}^{r}}
\newcommand{\teh}{\tilde{h}}
\newcommand{\cdp}{{\cd'}}\newcommand{\xphii}{X_{\phi(i)}}
\newcommand{\inv}{^{-1}}
\newcommand{\fq}{{\mtr f_{ Q}}}%{f_Q}{\mtr f_{ _Q}}
\newcommand{\tr}{\mtr{tr}}
\newcommand{\rtwone}{R_{21}R}
\newcommand{\ccad}{{\cc_{\mtr{ad}}}}
\newcommand{\ccpt}{{\cc_{\mtr{pt}}}}
\newcommand{\qtr}{quasi-triangular\;}
\newcommand{\trq}{\tr_q}
\newcommand{\lkeravi}{\lker_A(V_i)}
\newcommand{\lkeravj}{\lker_A(V_j)}
\newcommand{\blml}{\blam_L} 
\newcommand{\phir}{\phi_R}
\newcommand{\kda}{{  \Phi(A)}}
\newcommand{\gpt}{{G_\pt}}
\newcommand{\mtcr}{{\mtc R}}
\newcommand{\mtcil}{\mtc{I}_L}
\newcommand{\un}{\unu}
\newcommand{\tfl}{\mtc{T}}
\newcommand{\barzm}{\barz(M)}
\newcommand{\barzn}{\barz(N)}
\newcommand{\ccr}{\mtc R^{\cc}}
\newcommand{\ulc}{\ul{\cc}}
\newcommand{\jcdpt}{{\overline{\mtc J}_{\cd_\pt}}}
\newcommand{\pimx}{\pi_{M;\;X}}
\newcommand{\pinx}{\pi_{N;\;X}}
\newcommand{\acc}{{\mathrm A_\cc}}
\newcommand{\epsu}{\eps_\unu}
\newcommand{\jpte}{{\mtcj_{\cc_\pt}^e}}
\newcommand{\ob}{\mtr{Obj}}
\newcommand{\obc}{\mtr{Obj(\cc)}}
\newcommand{\ccop}{\cc^{\mtr{op}}}
\newcommand{\mtf}{{\mathfrak F}}%{\mtc F_\lam}
\newcommand{\mtfi}{\mtc F^{-1}_\lam}
\newcommand{\wti}{{\widetilde{\mtc I}}}
\newcommand{\wtj}{{\widetilde{\mtc J}}}
\newcommand{\wkcc}{\widehat{K(\cc)}}
\newcommand{\ron}{{\frac{\ro}{x_1}}}
\newcommand{\elcd}{\ell_\cd}
\newcommand{\mcid}{\mtc I_\cd}
\newcommand{\wtlam}{\widetilde{\lam}}
\newcommand{\mcidp}{\mtc I_{\cd'}}
\newcommand{\wtildelcd}{\widetilde{\elcd}}
\newcommand{\wtildelcdp}{\widetilde{\ell_{\cd'}}}
\newcommand{\cpt}{\cc_{\mtr{pt}}}
\newcommand{\cdpte}{{\cd_\pt^e}}
\newcommand{\mtcv}{{\mtc V}}
\newcommand{\barzr}{\barz_\cd}
\newcommand{\barzv}{\barz(V)}
\newcommand{\acd}{\mathrm A_\cd}
\newcommand{\czrcd}{\cz_\cc(\cd)}
\newcommand{\sml}{\Small}
\newcommand{\bs}{\blue{\Small }}
\newcommand{\yd}{Yetter-Drinfeld}
\newcommand{\sumitor}{\sum_{i=0}^r}
\newcommand{\cdop}{\cd^{\mtr{op}}}
\newcommand{\ccrev}{\cc^{\mtr{rev}}}
\newcommand{\barz}{{\bar{\mathrm Z}}}
\newcommand{\etl}{etale\;}
\newcommand{\czca}{\cz(\ca)}
\newcommand{\clcrd}{\mtr{Cl}(\cc:\cd)}
\newcommand{\tetx}{\text}
\newcommand{\widehta}{\widehat}
\newcommand{\wdhat}{\widehat}
\newcommand{\wht}{\widehat}
\newcommand{\cofa}{{\mathbb C[\mtc B]}}
\newcommand{\wdt}{\widehat}
\newcommand{\dl}{{^\#}}
\newcommand{\comx}{\mathbb C}
\newcommand{\sgj}{{\sg(j)}}
\newcommand{\mujo}{\mu_\jo}
\newcommand{\mujtw}{\mu_\jtw}
\newcommand{\adz}{a^{\#}}
\newcommand{\bdz}{b^{\#}}
\newcommand{\spr}{S^\perp}
\newcommand{\cofs}{\comp [S]}
\newcommand{\spz}{S^{\perp_z}}
\newcommand{\omz}{\omega_z}
\newcommand{\zg}{\mathrm{Z}(S)}
\newcommand{\aling}{{\al \in g}}
\newcommand{\blkg}{\mtr{Bl}(g)}
\newcommand{\clsg}{\mtr{Cl}(g)}
\newcommand{\mtadinv}{\mtc G^{{-1}}}%^{{\wdht A}}
\newcommand{\muk}{\mu_{k}}
\newcommand{\mta}{\mtc F}%^{A}
\newcommand{\cofad}{\comp[\wdht A]}
\newcommand{\wtau}{\wdht{\tau}}
\newcommand{\mtainv}{{\mta}^{-1}}
\newcommand{\wdht}{\widehat}
\newcommand{\augm}{\mtr{aug}}
\newcommand{\mua}{\wdht {\wdht a}}
\newcommand{\aps}{A//S}
\newcommand{\krn}{\mtr{ker}}
\newcommand{\cssa}{\cc(S, A)}
\newcommand{\aug}{\mtr{aug}}
\newcommand{\rss}{{\big|_S}}
\newcommand{\gprp}{g^\perp}
\newcommand{\alins}{{s \in S}}
\newcommand{\gm}{\gamma}
\newcommand{\sz}{s^{D}}
\newcommand{\wmu}{\widehta{\mu}}
\newcommand{\wmui}{\widehta{\mu}_i}
\newcommand{\wmuj}{\widehta{\mu}_j}
\newcommand{\wch}{\widehta{\ch}}
\newcommand{\cO}{\mtc{O}}
\newcommand{\wzd}{\widehat{d}}
\newcommand{\wpm}{\widehat{P}}
\newcommand{\wps}{\widehat{p}}
\newcommand{\gal}{\mtr{Gal}}
\newcommand{\galkq}{\gal(\mathbb K/\mathbb Q)}
\newcommand{\sgh}{\sg_{ _{H}}}
\newcommand{\sggi}{{\sg(i)}}
\newcommand{\sge}{\sg_{_{\widehat R}}}
\newcommand{\unue}{{\unu_{\cecc}}}
\newcommand{\rk}{\mtr{rank}}
\newcommand{\mtcf}{\mtc {F}}
\newcommand{\core}{\mtr{core}}
\newcommand{\wsgf}{\widehat{{\sg}_{ _F}}}
\newcommand{\sghstar}{{{\sg}_{ _{H^*}}}}
\newcommand{\we}{\widehta{E}}
\newcommand{\sumktom}{\sum_{k=0}^m}
\newcommand{\wf}{\widehat{F}}
\newcommand{\hsgj}{\widehat{\sg}(j)}
\newcommand{\whsgi}{\widehta{\sg}(i)}
\newcommand{\wpp}{\widehat{p}}
\newcommand{\dimccj}{\dim(\cc^j)}
\newcommand{\tauj}{{\tau(j)}}
\newcommand{\dimcctauj}{\dim(\cc^\tauj)}
\newcommand{\etas}{{\eta(s)}}
\newcommand{\mcc}{{M_\cc}}%{m_H}
\newcommand{\wal}{\widehta{\al}}
\newcommand{\wj}{\widehat{\mtc J}}
\newcommand{\galc}{\mtr{Gal}_{\cc}}
\newcommand{\galz}{\mtr{Gal}_{\czcc}}
\newcommand{\wjr}{\widehat{J}_{R}}
\newcommand{\dimcck}{\dim(\cc^k)}
\newcommand{\wgrcc}{\widehat{\mtr{Gr}(\cc)}}
\newcommand{\nchi}{{\frac{\ch_i}{\di }}} \newcommand{\nchj}{{\frac{\ch_j}{\dxj}}}
\newcommand{\wni}{{\widehat{n}_i}}
\newcommand{\sgte}{\widetilde{\sg_E}}
\newcommand{\mtad}{\mtc G}
\newcommand{\whj}{\widehta{h}_j}
\newcommand{\jdl}{{j\dl}}
\newcommand{\wcfcc}{\widehat{\cfcc}}
\newcommand{\mutauj}{\mu_{\tau(j)}}
\newcommand{\tauk}{\tau(k)}
\newcommand{\muzm}{{\mu_0^{-}}}
\newcommand{\sqrtog}{\sqrt{|G|}}
\newcommand{\muz}{\mu_0}
\newcommand{\njtw}{n_\jtw}
\newcommand{\njo}{n_\jo}
\newcommand{\fjo}{F_\jo}
\newcommand{\fjtw}{F_\jtw}
\newcommand{\wta}{\widehat{A}}
\newcommand{\dol}{{^{\circ}}}
\newcommand{\bdl}{{b\dl}}
\newcommand{\jdol}{{j\dol}}
\newcommand{\fj}{F_j}
\newcommand{\cwta}{\comp[\wta]}
\newcommand{\hx}{\widehta{x}}
\newcommand{\hy}{\widehta{y}}
\ifdefined\cal
  \renewcommand{\cal}{\mtc A_{\al}}
\else
  \newcommand{\cal}{\mtc A_{\al}}
\fi
\newcommand{\xuu}{x_{uu}}
\newcommand{\wxuu}{\widehat{\xuu}}
\newcommand{\xvv}{x_{vv}}
\newcommand{\xuv}{x_{uv}}
\newcommand{\xmn}{x_{m,n}}
\newcommand{\buvmn}{B^{u,v}_{m,n}}
\newcommand{\blm}{\blam}
\newcommand{\dimccr}{\dim(\cc^r)}
\newcommand{\adl}{a\dl}
\newcommand{\sumltom}{\sum_{l=0}^m}
\newcommand{\mbq}{\mathbb Q}
\newcommand{\mbqs}{\mathbb Q(S)}
\newcommand{\mbk}{\mathbb K}
\newcommand{\mz}{\mathbb Z}
\newcommand{\wsgj}{\widehat{\sigma}(j)}
\newcommand{\wsgi}{\widehat{\sigma}(i)}
\newcommand{\wg}{\widehat{g}}
\newcommand{\wtf}{\widehat{F}}
\newcommand{\galqspq}{\mtr{Gal}(\mathbb Q(S)/\mathbb Q)}
\newcommand{\cctauj}{\cc^{\tau(j)}}
\newcommand{\cctauk}{\cc^{\tau(k)}}
\newcommand{\wtfj}{\widetilde{F_j}}
\newcommand{\wfj}{\widetilde{F_j}}
\newcommand{\wtmuj}{\widetilde{\mu_j}}
\newcommand{\wmtcfj}{{\widetilde{\mtc F}_j}}
\newcommand{\mtfr}{\mtr{F_a}}
\newcommand{\wdr}{R_\comp^*}
\newcommand{\fgph}{{F_{G/H}}}
\newcommand{\wcfj}{\wmtcfj}
\newcommand{\nxi}{{\frac{x_i}{\di }}}
\newcommand{\nxs}{{\frac{x_s}{d_s}}}
\newcommand{\mtfme}{\mtc F}
\newcommand{\chic}{\ch_i^{\circ}}
\newcommand{\chjc}{\ch_j^{\circ}}
\newcommand{\mtfsh}{{\mtc F_\lam}}%{\ul{\mtc F}}
\newcommand{\mupq}{{\mu_{pq}}}
\newcommand{\tlam}{{\widetilde{\lam}}}
\newcommand{\chid}{{\ch_i^{\circ}}}
\newcommand{\rc}{{R_\comp}}
\newcommand{\rgo}{{\mathbb R_{\geq 0}}}
\newcommand{\sumrorc}{{{\sum\limits_{\ro \in \rc}}}}
\newcommand{\aliro}{{\ro(x_i)}}
\newcommand{\tomega}{\widetilde{\omega}}
\newcommand{\barjd}{{\bar{\mtc J_\cd}}}
\newcommand{\lbarcj}{{\frac{C_j}{{\dim(\mathcal C^j)}}}}
\newcommand{\omtcb}{{\overline{\mathcal B}}}
\newcommand{\whr}{{\widehat{R}}}
\newcommand{\nxj}{\frac{x_j}{\dxj}}
\newcommand{\nxk}{\frac{x_k}{d_k}}
\newcommand{\onkij}{{\overline{N^k_{ij}}}}
\newcommand{\sgk}{{\sigma(k)}}
\newcommand{\sgl}{{\sigma(l)}}
\newcommand{\fqi}{{\fq^{-1}}}
\newcommand{\wdb}{{\widehat{\mtc B}}}
\newcommand{\mtcb}{{\mtc B}}
\newcommand{\nif}{{h_i}}%{{\frac{1}{N^{0}_{ii^*}}}}
\newcommand{\rb}{(R, \mtc B)}
\newcommand{\nxip}{{\frac{x_{i'}}{d_{i'}}}}
\newcommand{\mujp}{{\mu_{j'}}}
\newcommand{\etai}{{\eta(i)}}
\newcommand{\wsg}{{\widehat{\sg}}}
\newcommand{\wsgh}{{\wsg_{ _{H}}}}
\newcommand{\wtaui}{{\widehat{\tau}(i)}}
\newcommand{\wsghstar}{{\wsg_{H^*}}}
\newcommand{\wtauj}{{\wtau(j)}}
\newcommand{\weta}{{\widehat{\eta}}}
\newcommand{\detai}{{d_{ _{\eta(i)}}}}
\newcommand{\hbz}{{(H, \mtc B, \mu_1)}}
\newcommand{\whbz}{{\widehat{\hbz}}}
\newcommand{\tsgh}{{{\widetilde{\sgh}}}}
\newcommand{\ghb}{{G_\hb}}
\newcommand{\taujo}{{\tau(\jo)}}
\newcommand{\taujtw}{{\tau(\jtw)}}
\newcommand{\mutauk}{{\mu_{\tauk}}}
\newcommand{\hetai}{{h_{ _\etai}}}
\newcommand{\xetai}{{x_{ _\etai}}}
\newcommand{\wn}{{\widehat{n}}}
\newcommand{\wh}{{\widehat{h}}}
\newcommand{\distar}{{d_{i^*}}}
\newcommand{\dwtaui}{{d_{ _{\wtaui}}}}
\newcommand{\sumiptom}{{\sum_{\ip=0}^m}}
\newcommand{\alitaugj}{{\al_{ _{i\tau_g(j)}}}}
\newcommand{\dtaugj}{{d_{ _{\tau_g(j)}}}}
\newcommand{\mip}{{M(\ip)}}
\newcommand{\sumttom}{{\sum_{t=0}^m}}
\newcommand{\muxi}{{\mu_{ _{[X_i]}}}}
\newcommand{\muxip}{{\mu_{ _{[X_{\ip}]}}}}
\newcommand{\ncj}{{\frac{C_j}{\dim(\cc^j)}}}
\newcommand{\jp}{{j'}}
\newcommand{\minv}{{M^{-1}}}
\newcommand{\tfq}{{\widehat{\fq}}}
\newcommand{\catcecc}{{\mtr{CE}(\cc)}}
\newcommand{\wcatfcc}{{\widehat{\catfcc}}}
\newcommand{\mforall}{{\;\;\text{for all}\;\;}}
\newcommand{\what}{\widehat}
\newcommand{\wfz}{{\widehat{F}_0}}
\newcommand{\hbfr}{{(H, \mtc B, \fp)}}
\newcommand{\sgn}{{\mtr{sgn}}}
\newcommand{\wir}{{\widehat{R}}}
\newcommand{\gcc}{{G(\cc)}}
\newcommand{\jccpt}{{J_{ _{\ccpt}}}}
\newcommand{\jccad}{{J_{ _{\ccad}}}}
\newcommand{\hs}{{(L,\;\mtc S)}}
\newcommand{\rbad}{{H_{ _{ad}}}}
\newcommand{\hbad}{{\hb_{ad}}}%{{(\mtr H_{ad}, \mtc B_{ad})}}
\newcommand{\jhbad}{{J_{\hbad}}}
\newcommand{\htt}{{(K, \mtc T)}}
\newcommand{\jhtt}{{\mtc J_{ _{\htt}}}}
\newcommand{\jhs}{{\mtc J_{ _{\hs}}}}
\newcommand{\lamhs}{{\lam_{ _{\hs}}}}
\newcommand{\lamhtt}{{\lam_{ _{\htt}}}}
\newcommand{\coo}{{co}}
\newcommand{\wdhad}{{(\wdh)_{ad}}}
\newcommand{\had}{{H_{ad}}}
\newcommand{\wdh}{\widehat{H}}
\newcommand{\whbad}{{\whb_{ _{ad}}}}
\newcommand{\kerhb}{{\ker_{ _{\hb}}}}
\newcommand{\gwdh}{{G(\wdh)}}
\newcommand{\nxl}{\frac{x_l}{d_l}}
\newcommand{\proditom}{{\prod_{i=0}^m}}
\newcommand{\prodjtom}{{\prod_{j=0}^m}}
\newcommand{\wdhn}{{\wdh^{(n)}}}
\newcommand{\hn}{{H_{(n)}}}
\newcommand{\nox}{{\fp(x)}}
\newcommand{\mujstar}{{\mu_{j^\#}}}
\newcommand{\sco}{{S^\coo}}
\newcommand{\rrad}{{I(1)}}%{R_{ _{\mtr{ad}}}}
\newcommand{\istar}{{i^*}}
\newcommand{\mtcs}{{\mtc S}}
\newcommand{\lamccad}{{{\lam_{\ccad}}}}
\newcommand{\lamczccad}{{{\lam_{\czcc_{ad}}}}}
\newcommand{\wtm}{{\widetilde{m}}}
\newcommand{\cczerog}{{\cc^0_G}}
\newcommand{\zd}{{\mathbb Z_d}}
\newcommand{\ucc}{{\mtc U(\cc)}}
\newcommand{\ucdcc}{{\mtc U_\cd(\cc)}}
\newcommand{\oucdcc}{{|\mtc U_\cd(\cc)|}}
\newcommand{\uczcc}{{\mtc U(\czcc)}}
\newcommand{\czccpt}{{\czcc_{pt}}}
\newcommand{\cg}{{[G,G]}}
\newcommand{\wtp}{{\widehat{P}}}
\newcommand{\pie}{{\pi_e}}
\newcommand{\cdpt}{{\cd_{\pt}}}
\newcommand{\focc}{{\fpcc}}
\newcommand{\wtlp}{{\widehat{p}}}
\newcommand{\wlamczccad}{{\widetilde{\lam}_{\czccad}}}
\newcommand{\wlamccad}{{\widetilde{\lam}_{\ccad}}}
\newcommand{\oucc}{{|\ucc|}}
\newcommand{\ccadpt}{{{(\ccad)}_{\pt}}}
\newcommand{\oG}{{|G|}}
\newcommand{\oN}{{|N|}}
\newcommand{\oH}{{|H|}}
\newcommand{\ccgad}{{\cc^G_{ad}}}
\newcommand{\dimCi}{{\dim(\cc^i)}}
\newcommand{\dimCj}{{\dim(\cc^j)}}
\newcommand{\dimCk}{{\dim(\cc^k)}}
\newcommand{\ckij}{{c^k_{ij}}}
\newcommand{\pkij}{{p^k_{ij}}}
\newcommand{\Vi}{{V_i}}
\newcommand{\wtd}{\widetilde}
\newcommand{\mtrce}{{\mtr{CE}}}
\newcommand{\wtmu}{\widetilde{\mu}}
\newcommand{\ceczcc}{\mtrce(\czcc)}
\newcommand{\tch}{\widetilde{\ch}}
\newcommand{\chpp}{{\ch^{''}}}
\newcommand{\lbardm}{\overline{d}_m}
\newcommand{\lbardt}{\frac{\mtr{D}_t}{\dim(\cd^t)}}
\newcommand{\xisstar}{{X_{s^*}}}%{{X_{{i_s}^*}}}
\newcommand{\chit}{\ch_t}%{{\ch_{ _{i_t}}}}
\newcommand{\chitstar}{\ch_{t^*}}%{{\ch_{ _{i_{t^*}}}}}
\newcommand{\chisstar}{\ch_{s^*}}%{{\ch_{ _{i_{s^*}}}}}
\newcommand{\chis}{{\ch_{ _{i_s}}}}
\newcommand{\ccpp}{{\cz_2(\cc)}}
\newcommand{\ma}{{\mtr A}}%{\mathbb A}%{\ma}
\newcommand{\sgf}{\sg_{_F}}
\newcommand{\mtjccp}{\mtc J_{\ccp}}
\newcommand{\mtjcdp}{\mtj(\cdp)}
\newcommand{\mtjce}{\mtj(\ce)}
\newcommand{{\bm}}{{\overline{m}}}
\newcommand{\sumrtom}{\sum_{r=0}^m}
\newcommand{\nzm}{{Z(M)}}
\newcommand{\ru}{R(\unu)}
\newcommand{\ml}{{\mtr L}}%{{\mathbb L}}%{\ml}
\newcommand{\fcjps}{{F(\ccjps)}}
\newcommand{\fcjpt}{{F(\ccjpt)}}
\newcommand{\tp}{{t'}}
\newcommand{\otmtha}{{\ot_\ma}}
\newcommand{\mmino}{{m_{-1}}}
\newcommand{\nmino}{{n_{-1}}}
\newcommand{\bigop}{\big(}
\newcommand{\bigcp}{\big)}
\newcommand{\dmino}{{_{-1}}}
\newcommand{\dzero}{{_{0}}}
\newcommand{\cresal}{\mtr{CFRes}^A_L}
\newcommand{\pil}{{\pi}}%_{\ml}}}
\newcommand{\xic}{{x_i^{\circ}}}
\newcommand{\xjc}{{x_j^{\circ}}}
\newcommand{\dimccpt}{{\dim(\ccpt)}}
\newcommand{\piz}{\pi_e}
\newcommand{\kcd}{{K(\cd)}}
\newcommand{\jccp}{{\mtc J_{ _\ccp}}}
\newcommand{\xit}{X_t}%{{X_{ _{i_t}}}}
\newcommand{\xitstar}{{X_{t^*}}}%{{X_{ _{i_t}}}}
\newcommand{\xis}{X_s}%{{X_{ _{i_s}}}}
\newcommand{\rj}{{\mtc R_j}}
\newcommand{\wtpres}{{{\wtp{\big|_{\ccp}}}}}
\newcommand{\jcc}{{\mtcj_{\cc}}}
\newcommand{\jcdp}{{\mtcj_{\cdp}}}
\newcommand{\dimccp}{{\dim(\ccp)}}
\newcommand{\dimrj}{{\dim(\rj)}}
\newcommand{\stabj}{{\mtr{stab}_j}}
\newcommand{\cccd}{{{\small(\cc\big/ \cd)_r}}}
\newcommand{\vpt}{{\mtc P^{\pt}}}
\newcommand{\qpt}{{\mtc Q^{\pt}}}
\newcommand{\vf}{{\mtc P^{f}}}
\newcommand{\qf}{{\mtc Q^{f}}}
\newcommand{\vp}{{\mtc P}}
\newcommand{\vpccpt}{{\vp(\ccpt)}}
\newcommand{\alp}{{\al_p}}
\newcommand{\cccsd}{{(A/B)_r}}
\newcommand{\mh}{\mtc H}
\newcommand{\almcd}{\lamcd} 
\newcommand{\xim}{x_m}%{{X_{ _{i_m}}}}
\newcommand{\is}{{\mtc I_S}}
\newcommand{\mcci}{{M_{\cc}(i)}}
\newcommand{\mcdi}{{M_{\cd}(i)}}
\newcommand{\wpkij}{{\wp_k(i,j)}}
\newcommand{\A}{{\mathbb A}}
\newcommand{\dimcci}{{\dim(\cc^i)}}
\newcommand{\nchk}{{\frac{\ch_k}{d_k}}}
\newcommand{\jinjccp}{{j\in \jccp}}
\newcommand{\jinjccpt}{{j\in \jccpt}}
\newcommand{\jinjcd}{{j\in \jcd}}
\newcommand{\ellcd}{{\ell_\cd}}
\newcommand{\classnu}{{\mtr{Class}(\nu)}}
\newcommand{\mcd}{{M_\cd}}
\newcommand{\wtc}{{\widehat{\mtr{C}}}}
\newcommand{\fqcd}{{\fq^\cd}}
\newcommand{\fqcc}{{\fq^\cc}}
\newcommand{\rjcapcd}{{\mtc {R}(\cd)_j}}
\newcommand{\mzcd}{{\cz_2(\cd}}
\newcommand{\brj}{{\overline{\rj}}}

\newcommand{\azp}{{b_0}}%{{a^0_p}}
\newcommand{\azq}{c_0}%{{a^0_q}}
\newcommand{\azpq}{{a^0_{pq}}}
\newcommand{\agp}{b_g}%{{a^g_p}}
\newcommand{\agq}{c_g}%{{a^g_q}}
\newcommand{\agpq}{{a^g_{pq}}}
\newcommand{\irrcdp}{{\irr(\cdp)}}
\newcommand{\aly}{\al_Y}
\newcommand{\alz}{\al_Z}
\newcommand{\cdppt}{{\cdp_\pt}}
\newcommand{\ccg}{{\cc_g}}
\newcommand{\psixi}{{\psi_{[X_i]}}}
\newcommand{\psixip}{{\psi_{[X_\ip]}}}
\newcommand{\lamcdp}{{\lam_\cdp}}
\newcommand{\stabc}{{\mtr{stab}}}
\newcommand{\ccptcapccad}{{\ccpt\cap\ccpt}}
\newcommand{\cdad}{{\cd_{\ad}}}

\newcommand{\sone}{{s_1}}
\newcommand{\alprime}{{\al^{'}}}
\newcommand{\kcrcd}{{\mh(\cd)}}%{{K(\cc:\cd)}}%{{\kc//\kcd}}
\newcommand{\ccrcp}{{K(\cc:\ccp)}}%{{K(\cc)//K(\ccp)}}
\newcommand{\lamccp}{\lam_{ _\ccp}}
\newcommand{\crcdad}{{\ccrcd_{\ad}}}
\newcommand{\ucrcdad}{{U_{\ccrcd_{\ad}}}}
\newcommand{\ukcrcd}{{U_{\kcrcd}}}
\newcommand{\ofp}{{\overline{\fp}}}
\newcommand{\rcdxi}{{R_{ _\cd}(X_i)}}
\newcommand{\rcdxj}{{R_\cd(X_j)}}
\newcommand{\rcdxk}{{R_\cd(X_k)}}
\newcommand{\wtlamcd}{{\wtlam_\cd}}
\newcommand{\kcad}{{K(\ccad)}}
\newcommand{\rnu}{{r_\nu}}
\newcommand{\brnu}{{R_\nu}}
\newcommand{\kcrcdad}{{\kcrcd_{\ad}}}
\newcommand{\pkcrcd}{{P_{ _{\kcrcd}}}}
\newcommand{\xnu}{{X_\nu}}
\newcommand{\pcd}{{P_{ _\kcrcd}}}
\newcommand{\pcdsq}{{P_{ _\kcrcd}^2}}
\newcommand{\fco}{{co}}
\newcommand{\cde}{{\cd^E}}
\newcommand{\stabcdx}{{\stabc_{\cd}(X)}}
\newcommand{\stcd}{{\stabc_\cd}}
\newcommand{\expp}{{\exp_p}}
\newcommand{\ckad}{{\ck_{\mathsf{ad}}}}
\newcommand{\oucaad}{{U(\ccad)}}
\newcommand{\caad}{{\ca_{ad}}}
\newcommand{\caadpt}{{(\ca_{ad})_{\pt}}}
\newcommand{\capt}{{\ca_{pt}}}
\newcommand{\caadad}{{{\ca^{(2)}_{ad}}}}
\newcommand{\caadadpt}{{\ca^{(2)}_{ad}}_{\pt}}%{{\caadad_{\pt}}}
\newcommand{\xp}{{X_p}}
\newcommand{\ucd}{{\mtc U(\cd)}}
\newcommand{\rg}{{\mtr{rank}(\cc_g)}}
\newcommand{\barcp}{{\overline{P}_{ _\cc}}}%\barcp_g
\newcommand{\barcpg}{{\overline{P}_{ _\ccg}}}%\barcp_g
\newcommand{\barcpone}{{\overline{P}_{ _{\cc_1}}}}
\newcommand{\rctwo}{{r_{\cc^{(2)}}}}
\newcommand{\wkcaveecb}{{\widehat{\mk(\caveecb)}}}
\newcommand{\mk}{{\mtr{K}}}
\newcommand{\wkcd}{{\widehat{\mk(\cd)}}}
\newcommand{\wkca}{{\widehat{\mk(\ca)}}}
\newcommand{\wkcb}{{\widehat{\mk(\ccb)}}}
\newcommand{\kca}{{\mk(\ca)}}
\newcommand{\kcb}{{\mk(\ccb)}}
\newcommand{\caveecb}{{\ca\vee\ccb}}
\newcommand{\DB}{\text{dual-Burnside}}
\newcommand{\db}{\text{dual-Burnside}}
\newcommand{\cbad}{{\ccb_{ad}}}
\newcommand{\lamcdad}{{\lam_\cdad}}
\newcommand{\cfca}{{\cf(\ca)}}
\newcommand{\cfcb}{{\cf(\cb)}}
\newcommand{\kccp}{{K(\ccp)}}
\newcommand{\rankcc}{{\rank(\cc)}}
\newcommand{\scrg}{{\mathscr G}}
\newcommand{\scra}{{\mathscr A}}
\newcommand{\scrb}{{\mathscr B}}
\newcommand{\scrc}{{\mathscr C}}
\newcommand{\scrd}{{\mathscr D}}
\newcommand{\wnu}{{\widetilde{\nu}}}

\newcommand{\chx}{{\ch_X}}
\newcommand{\wirrc}{{\widehat{\irrcc}}}

\newcommand{\genx}{{\langle X\rangle}}
\newcommand{\zccx}{{Z_\cc(X)}}
\newcommand{\zccxt}{{Z_\cc(X_t)}}
\newcommand{\hlrd}{{\mtr{Cl}({H}:{L})}}
\newcommand{\pu}{\green{P-U}\;}
\newcommand{\pij}{{\pi(j)}}
\newcommand{\mux}{{\mu_X}}
\newcommand{\geny}{{\langle Y\rangle}}
\newcommand{\perpproj}{{\perp^{\mathsf{proj}}}}
\newcommand{\wl}{{\widehat{L}}}
\newcommand{\gpq}{{G_{pq}}}
\newcommand{\fd}{{\mathsf{f}}}
\newcommand{\sd}{{\mathsf{s}}}

\newcommand{\dfp}{{\underline{d\fp}}}

\newcommand{\nj}{{n_j}}
\newcommand{\sj}{{z_j}}
\newcommand{\crx}{{{\mtc R}_X}}
\newcommand{\ccjx}{{\cc^{j_X}}}

\newcommand{\barjcd}{{\bar{J}_\cd}}
\newcommand{\lbarj}{\bar{\bf j}}
\newcommand{\gfs}{{\mathbb G_{fs}}}
\newcommand{\CoH}{\operatorname{H}}
\newcommand{\roc}{{\ro_{ _C}}}
\newcommand{\mcC}{\mathcal{C}}
\newcommand{\Sum}{\displaystyle\sum}
\newcommand{\ww}{{\widehat{w}}}

\newcommand{\jcad}{J_{\ccad}}
\newcommand{\cbfs}{{\ccb_{fs}}}
\newcommand{\vfs}{{\vect_{fs}}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\vsts}{{\vect_{\Z_s\times \Z_s}}}
\newcommand{\bcfs}{{\ccb_{fs}}}

\newcommand{\bx}{\mathbf{X}}
\newcommand{\by}{\mathbf{Y}}
\newcommand{\s}{\sigma}
\newcommand{\bfx}{\mathbf{X}}
\newcommand{\bfy}{\mathbf{Y}}
\providecommand{\1}{}\renewcommand{\1}{{\mathds{1}}}
\newcommand{\unu}{\mathds{1}}
\newcommand{\unitobj}{\mathds{1}}
\newcommand{\ccb}{{\mathcal B}}
\newcommand{\cc}{\mathcal{C}}

\newcommand{\bn}{\begin}
\newtheorem{quest}{Question}%[theorem]{Question}%
\newcommand{\bdr}{\bn{dr}}
\newcommand{\edr}{\end{dr}}
\newcommand{\bnq}{\bn{quest}}
\newcommand{\enq}{\end{quest}}
\newcommand{\bnnd}{\bn{nd}}
\newcommand{\ennd}{\end{nd}}
\newtheorem{thmmmm}{Theorem}
\newtheorem{thmmm}{Theorem}
\newtheorem{thmm}{Theorem} % This defines the Theorem environment
\newtheorem{fact}[thmm]{Fact}
\newtheorem{mfact}[thmmm]{MyFact} % This defines the Lemma environment to share the same counter as the Theorem environment.
\newcommand{\bnfct}{\bn{fact}}
\newcommand{\enfct}{\end{fact}}

\newcommand{\bnmfct}{\bn{mfact}}
\newcommand{\enmfct}{\end{mfact}}

\newtheorem{tdo}[thmmmm]{ToDo}
\newcommand{\bntd}{\bn{tdo}}
\newcommand{\entd}{\end{tdo}}
\usepackage{color}
\usepackage{xcolor}
\newcommand{\blueish}{\textcolor[rgb]{.00, .00, 0.80}}
\newcommand{\redish}{\textcolor[rgb]{0.80, .00, .00}}
\newcommand{\greenish}{\textcolor[rgb]{0.00, 0.50, .00}}
\newcommand{\bls}{\blueish}
\newcommand{\gls}{\greenish}
\newcommand{\rls}{\redish}
\newcommand{\bluiesh}{{\blueish}}

\newcommand{\czpcd}{{\cz_2(\cd)}}
\newcommand{\bsg}{{\Sigma}}
\newcommand{\bgm}{{\Gm}}
\newcommand{\bargl}{{\barg(A_l)}}
\newcommand{\repal}{{\rep(A_l)}}
\newcommand{\ccbz}{{\ccb_0}}
\newcommand{\ccblam}{{\ccb_\lam}}

\newcommand{\gab}{{G_{ab}}}
\newcommand{\czccadpt}{{{\czccad}_\pt}}
\newcommand{\cga}{{C_G(a)}}
\newcommand{\vag}{{V_{a,\gamma}}}
\newcommand{\zq}{{\Z_q}}
\newcommand{\zmp}{{\Z_p}}
\newcommand{\supp}{{\mathsf{supp}}}
\newcommand{\ix}{{i_X}}

\newcommand{\cdx}{{\cd X}}
\newcommand{\kcdx}{{k_\cdx}}

\newcommand{\czp}{{\cz_2}}
\newcommand{\ccone}{{\cc_1}}
\newcommand{\mC}{\cc}
\newcommand{\dimccad}{{\dim(\ccad)}}
\newcommand{\my}{{m_Y}}
\newcommand{\sypi}{{S_{Y,\pi}}}
\newcommand{\szd}{{S_{Z,\delta}}}
\newcommand{\wtan}{With the above notations\; }

\newcommand{\gnu}{{G_\nu}}
\newcommand{\ellcdnu}{{\ell^\nu_\cd}}
\newcommand{\epsunu}{{\eps_\unu}}
\newcommand{\ccbnu}{{\ccb_\nu}}
\newcommand{\yinirrcd}{{Y\in \irrcd}}
\newcommand{\ndnu}{{n^\cd_\nu}}
\newcommand{\nck}{{\frac{C_k}{\dim(\cck)}}}
\newcommand{\tlamcc}{{\widetilde{\blam}_\cc}}
\newcommand{\blamcc}{{{\blam}_\cc}}
\newcommand{\blamcd}{{{\blam}_\cd}}
\newcommand{\tlamcd}{{\widetilde{\blam}_\cd}}
\newcommand{\ncy}{{\frac{C_Y}{\dim(\cc^Y)}}}
\newcommand{\ncx}{{\frac{C_X}{\dim(\cc^X)}}}
\newcommand{\ncz}{{\frac{C_Z}{\dim(\cc^Z)}}}
\newcommand{\ncw}{{\frac{C_W}{\dim(\cc^W)}}}

\newcommand{\cscd}{{\cs_\cd}}
\newcommand{\jcdfp}{{{\jcd}^{\mtr{FP}}}}
\newcommand{\jctwo}{{\mtc J_2}}
\newcommand{\psicdx}{{ \Psi^\cdp_X}}
\newcommand{\caj}{{\ca_j}}
\newcommand{\cscdczp}{{\cs^\cd_\czp}}
\newcommand{\clcc}{{\mtr{Cls}(\cc)}}
\newcommand{\nclcc}{{\overline{\mtr{Cls}}(\cc)}}
\newcommand{\csocd}{{\cs(\cd)}}

\newcommand{\ndx}{{\frac{X}{d_X}}}

\newtheorem{main}[theorem]{Main Theorem}
\newcommand{\zcdx}{{Z_\cd(X)}}
\renewcommand{\(}{\left(}
\renewcommand{\)}{\right)}
\newcommand{\dimx}{\dim\;X}

\newenvironment{restatetheorem}[1]
  {% begin code
   \par\addvspace{0.25\baselineskip}% Add vertical space similar to the theorem environment
   \noindent\textbf{Theorem \ref{#1}.}\ \itshape
  }
  {% end code
   \par\addvspace{0.25\baselineskip}
  }
\newenvironment{restatecorollary}[1]
  {% begin code
   \par\addvspace{0.25\baselineskip}% Add vertical space similar to the corollary environment
   \noindent\textbf{Corollary \ref{#1}.}\ \itshape
  }
  {% end code
   \par\addvspace{0.25\baselineskip}
  }  
\def\CAo{{\cc_A^{\hspace{1pt}0}}}

\def\o{{\otimes}}
\newcommand{\ndim}{{n_{dim}}}
\newcommand{\BC}{\mathbb{C}}
\newcommand{\BZ}{\mathbb{Z}}
\newcommand{\tzr}{{R}}
\def\LCA{{\mathcal{L}(\CA)}}
\def\CA{{\cc_A}}
\def\CB{{\cc_B}}
\def\CBo{{\cc_B^0}}
\newcommand{\e}{\varepsilon}
\newcommand{\ouczcc}{{|U(\czcc)|}}
\newcommand{\rhr}{{\rep(H,R)}}
\def\LoA{{\mathcal{L}_{\operatorname{obj}}(A)}}
\def\LaA{{\mathcal{L}_{\operatorname{alg}}(A)}}
\newcommand{\wtcd}{{\wtd{\cd}}}

\newcommand{\ji}{{j_i}}
\newcommand{\muji}{{\mu_{j_i}}}
\newcommand{\gwkc}{{G(\wkc)}}
\newcommand{\gwkd}{{G(\wkd)}}
\newcommand{\wkd}{{\widehat{K(\cd)}}}
\newcommand{\kc}{{K(\cc)}}
\newcommand{\wkc}{{\widehat{\kc}}}
\newcommand{\gdwkc}{{G_{ _{ _\cd}}(\wkc)}}
\newcommand{\kccad}{{K(\ccad)}}

\newcommand{\hczp}{{\mtc H(\czp)}}
\newcommand{\lamcc}{{\lam_{\cc}}}

\newcommand{\jzp}{{\mtc J_\czp}}
\newcommand{\mjtwo}{{\mtc J_2}}
\newcommand{\rt}{{\mathfs R_t}}
\newcommand{\ncd}{\operatorname{cd}}

\newcommand{\nrt}{{\frac{R_t}{\fprt}}}
\newcommand{\whacd}{{\widehat{\hacd}}}

\newcommand{\wtdk}{{\widetilde{K}}}

\newcommand{\hacd}{{\mh(\cd)}}
\newcommand{\hadc}{{\mh(\cd)}}

\newcommand{\rx}{{R_X}}
\newcommand{\ry}{{R_Y}}
\newcommand{\rz}{{R_Z}}

\newcommand{\nrx}{{\frac{R_X}{\fprx}}}%{{\overline{R_X}}}%
\newcommand{\nry}{{\frac{R_Y}{\fpry}}}%{{\overline{R_Y}}}%
\newcommand{\nrz}{{\frac{R_Z}{\fprz}}}%{{\overline{R_Z}}}
\newcommand{\whadc}{\whacd}
\newcommand{\nx}{{\frac{X}{\fp(X)}}}%{{\overline{X}}}%
\newcommand{\ny}{{\frac{Y}{\fpy}}}%{{\overline{Y}}}%
\newcommand{\nz}{{\frac{Z}{\fp(Z)}}}%{{\overline{Z}}}
\newcommand{\gdwka}{{G_{ _{ _\cd}}(\widehat{K(\ca)})}}

\newcommand{\mujd}{{\mu_{ _{\jcd}}}}
\newcommand{\gd}{{G_\cd}}
\newcommand{\dimca}{{\dim(\ca)}}

\newcommand{\rxstar}{{R_{X^*}}}
\newcommand{\wqghb}{{{G\whb}}}
\newcommand{\nrxstar}{{\frac{R_{X^*}}{\fp(R_{X^*}}}}
\newcommand{\nhacd}{{{\overline{\hacd}}}}
\newcommand{\mnhacd}{{m_ {_\overline{\hacd}}}}

\newcommand{\ohd}{{\overline{\hacd}}}
\newcommand{\hd}{{\hacd}}
\newcommand{\jid}{{j_i^\#}}
\newcommand{\whji}{\wh_{j_i}}
\newcommand{\ina}{{\in \mathbb A}}
\newcommand{\wohd}{{\widehat{\ohd}}}
\newcommand{\okc}{{\overline{\kc}}}
\newcommand{\nrzstar}{{\frac{R_{Z^*}}{\fp(R_{Z^*})}}}
\newcommand{\zp}{{z'}}
\newcommand{\wth}{{\widehat{H}}}
\newcommand{\wtll}{{\widehat{L}}}
\newcommand{\stde}{\text{standard element }}
\newcommand{\sbhg}{\text{sub-hypergroup }}
\newcommand{\ouhb}{|\mtc U\hb|}
\newcommand{\gwhb}{{G\whb}}
\newcommand{\wccb}{{\widehat{\ccb}}}
\newcommand{\hnx}{{\frac{X}{d_X}}}
\newcommand{\hny}{{\frac{Y}{d_Y}}}
\newcommand{\zhbx}{{Z_\hb(X)}}

\newcommand{\simeqcd}{{\simeq_{\cd}}}
\newcommand{\hacdad}{{\hacd_{\ad}}}
\newcommand{\hadcad}{{\hacd_{\ad}}}
\newcommand{\ccjt}{{\cc^{j_t}}}

\newcommand{\muy}{{\mu_Y}}
\newcommand{\muzi}{{\mu_Z}}
\newcommand{\xip}{{X_{\ip}}}
\newcommand{\mjy}{{M(Y)}}
\newcommand{\abrnhypg}{\text{abelian \bls{normalized} RN hypergroup }}
\newcommand{\ouls}{{|\mtc U(L)|}}

\newcommand{\mx}{{M(X)}}

\newcommand{\lamczp}{{\lam_\czp}}
\newcommand{\jczp}{{\mtc J_\czp}}
\newcommand{\bjtwo}{{\mtc J_2}}
\newcommand{\whd}{{\widehat{\hd}}}
\newcommand{\nuj}{{\nu_j}}
\newcommand{\nuk}{{\nu_k}}
\newcommand{\cpd}{{(\cc/\cd)}}
\newcommand{\te}{{\widetilde{E}}}
\newcommand{\nzstar}{{\overline{Z^*}}}
\newcommand{\lamul}{{u_L}}

\newcommand{\hzp}{{\mtc H(\czp)}}

\newcommand{\wtex}{{\wte_X}}
\newcommand{\wtenx}{{\wte_\nx}}
\newcommand{\whzp}{{\widehat{\hzp}}}

\newcommand{\ogd}{{|\gd|}}
\newcommand{\dimrx}{{\dim(R_X)}}

\newcommand{\zxcd}{{{z^\cd_X}}}
\newcommand{\dimcczp}{{\dim(\czp)}}
\newcommand{\dimcx}{{\dim(\cc^X)}}
\newcommand{\ccx}{{\cc^X}}
\newcommand{\zczpx}{{z^\czp_X}}
\newcommand{\gczp}{{G_\czp}}
\newcommand{\ogczp}{{|G_\czp|}}
\newcommand{\exi}{{\wte_{X_i}}}
\newcommand{\exj}{{\wte_{X_j}}}
\newcommand{\dx}{{d_X}}
\newcommand{\dy}{{d_Y}}
\newcommand{\dz}{{d_Z}}
\newcommand{\cdco}{{\cd^{\mathsf{co}}}}
\newcommand{\czpco}{{\czp^{\mathsf{co}}}}

\newcommand{\com}{{\mathsf{co}}}
\newcommand{\irc}{{\irrcc}}
\newcommand{\zcpx}{{z'(X)}}
\newcommand{\zxcp}{{z'(X)}}

\ncm{\ci}{\mtc{I}}
\newcommand{\tifq}{{\widetilde{f_Q}}} 
\newcommand{\tmu}{{\widetilde{\mu}}}
\newcommand{\kczcc}{{K(\czcc)}}
\newcommand{\tif}{{\widetilde{F}}}
\newcommand{\wkczcc}{{\widehat{\kczcc}}}
\newcommand{\zro}{{Z_\ro}}
\newcommand{\tis}{\widetilde{S}}
\newcommand{\tie}{\widetilde{E}}
\newcommand{\nid}{{N(i)}}
\newcommand{\ndc}{\text{\bls{[\;need citation\;]}}}
\newcommand{\wtwo}{{w^{(2)}}}
\newcommand{\mumi}{{\mu_\mi}}

\newcommand{\chione}{{\chi_{i_1}}}
\newcommand{\fqlamcd}{{\fq(\lamcd)}}
\newcommand{\dimczp}{{\dim(\czp)}}
\newcommand{\tfro}{{\tf_\ro}}
\newcommand{\gpr}{{G_{pr}}}
\newcommand{\ppq}{{\mathsf{Pt}_{pq}}}

\usepackage[a4paper,hmargin=28mm,vmargin=27mm,headheight=14pt]{geometry}
\usepackage{needspace}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{label=\textup{(\roman*)},ref=\textup{(\roman*)},leftmargin=2.3em,itemsep=3pt}
\allowdisplaybreaks[1]
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{2020 Mathematics Subject Classification}}{}
\makeatother
\hypersetup{pdftitle={Exponents and determinants in fusion categories},pdfauthor={Sebastian Burciu},
 pdfsubject={Fusion categories}}
\title[Exponents and determinants in fusion categories]{Exponents and determinants in fusion categories}
\author{Sebastian Burciu}
\address{Simion Stoilow Institute of Mathematics of the Romanian Academy, Bucharest, Romania}
\email{sebastian.burciu@imar.ro}
\date{}
\subjclass[2020]{18M20, 16T05, 20J06}
\keywords{Fusion category, Frobenius--Schur exponent, higher indicators,
Drinfeld center, twist, determinant}
\begin{document}
\raggedbottom
\lefthyphenmin=2 \righthyphenmin=3
\begin{abstract}
Let $\mathcal C$ be a spherical fusion category over $\mathbb C$.
We prove that the order of the double braiding in its Drinfeld
center is the least positive integer $r$ for which all normalized
Frobenius--Schur indicators $\nu_r(X)/\dim(X)$ of simple objects
are signs $\pm1$ compatible with the fusion rules. If the
Frobenius--Schur exponent of $\mathcal C$ is twice this order,
these signs define a faithful $\mathbb Z/2\mathbb Z$-grading on
$\mathcal C$ independent of the chosen spherical structure.
If $\mathcal C$ is integral of odd dimension, we decompose its
regular object into tensor squares and prove that the twist on
each induced object has determinant one under every fiber
functor on $\mathcal C$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:me-intro}
Let $H$ be a finite-dimensional semisimple Hopf algebra over
$\mathbb C$. Kashina conjectured that the exponent of $H$ divides
$\dim H$ \cite[p.~1261]{K99}, \cite[p.~159]{K00}. See also
\cite[\S3.1, p.~22]{KSZ} and \cite[\S1, p.~1]{KOS}.
Etingof and Gelaki stated Kashina's conjecture in
\cite[Conj.~4.6, p.~136]{EG99} and proved that $\exp H$ divides
$(\dim H)^3$ in \cite[Thm.~4.3]{EG99}.
Recently, Kashina, Oseledets and Sommerh\"auser proved
that $(\exp H)^3$ divides $(\dim H)^4$ if $\dim H$ is odd
\cite[Thm.~1.1]{KOS}. Two ingredients in their proof are a
decomposition of the regular representation as a sum of tensor
squares and an identity for the determinants of the canonical
tensor \cite[Prop.~5.2 and Lem.~3.1]{KOS}.

Etingof introduced the quasi-exponent $\operatorname{qexp}(\mathcal C)$
of a finite rigid tensor category $\mathcal C$ in
\cite[\S6, p.~655]{Eti}. For a fusion category it is the order
of the double braiding in the Drinfeld center. Following
\cite[Prop.~6.3(3), p.~656, and the remark on p.~657]{Eti},
we call it the \emph{exponent} of $\mathcal C$ and retain the
notation $\operatorname{qexp}(\mathcal C)$. For
$\mathcal C=\operatorname{Rep}(H)$ this exponent and the
Frobenius--Schur exponent both equal $\exp H$ by~\eqref{eq:me-coincide}.

For a spherical fusion category the Frobenius--Schur exponent is
either $\operatorname{qexp}(\mathcal C)$ or twice this integer,
by \cite[Thm.~5.5 and Prop.~6.1]{NS} applied to the twist in the center.
For modular categories Ng and Schauenburg obtained signed dimensions
as indicator values at the exponent \cite[Thm.~7.5]{NS}.
For pointed categories Natale characterized the exponent by a
one-dimensional character of the underlying group
\cite[Lem.~5.1 and Prop.~5.6(ii), pp.~263--264]{Nat07}.

Let $\mathcal C$ be a spherical fusion category over $\mathbb C$.
Write $\dim(X)$ for the spherical dimension of $X$ and $\nu_r(X)$
for its $r$th Frobenius--Schur indicator, the trace of the rotation
on $\operatorname{Hom}_{\mathcal C}(\mathbf1,X^{\otimes r})$
in~\eqref{eq:me-rotate-fs}. The Frobenius--Schur exponent of
$\mathcal C$ is the least $r>0$ for which $\nu_r(X)=\dim(X)$
for every simple $X$.
Let $\operatorname{Irr}(\mathcal C)$ be a set of representatives
of the simple objects and write $[V:U]$ for the multiplicity
of a simple object $U$ in $V$.

\Needspace{10\baselineskip}
Let $F_{\mathcal C}:\mathcal Z(\mathcal C)\to\mathcal C$ be the
forgetful functor from the Drinfeld center and $I_{\mathcal C}$
its right adjoint. Denote by $\theta$ the twist associated to the
chosen spherical structure. For $X,Y\in\mathcal C$ put
\begin{equation}\label{eq:me-space}
 \begin{aligned}
 \mathcal H_{\mathcal C}(X,Y)
   &=\operatorname{Hom}_{\mathcal C}(Y,F_{\mathcal C}I_{\mathcal C}(X)),\\
 \mathsf T_{X,Y}&\colon\mathcal H_{\mathcal C}(X,Y)
        \longrightarrow\mathcal H_{\mathcal C}(X,Y),\\
 \mathsf T_{X,Y}(f)&=F_{\mathcal C}(\theta_{I_{\mathcal C}(X)})\circ f
   \quad\text{for } f\colon Y\longrightarrow F_{\mathcal C}I_{\mathcal C}(X),\\
 \delta_{\mathcal C}(X,Y)&=\det\mathsf T_{X,Y}.
 \end{aligned}
\end{equation}
We take the determinant on the zero space to be one.

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:me-sign}
Let $\mathcal C$ be a spherical fusion category over $\mathbb C$
with any choice of spherical structure. The exponent
$\operatorname{qexp}(\mathcal C)$ is the least positive integer $r$
for which the normalized indicators $\lambda_X=\nu_r(X)/\dim(X)$,
$X\in\operatorname{Irr}(\mathcal C)$, satisfy
\begin{equation*}\tag{\ref*{eq:me-space}a}\label{eq:me-fusion}
 \lambda_X\in\{1,-1\},\qquad
 \lambda_U=\lambda_X\lambda_{X'}\quad
 \text{whenever }[X\otimes X':U]>0
\end{equation*}
for all simple $X,X',U$. At this least $r$ one has
\begin{equation*}\tag{\ref*{eq:me-space}b}\label{eq:me-sign}
 \mathsf T_{X,Y}^{r}=\lambda_X\operatorname{id}_{\mathcal H_{\mathcal C}(X,Y)}
      \quad\text{for all simple }X,Y .
\end{equation*}
The Frobenius--Schur exponent of $\mathcal C$ is $r$ if all signs
are positive and $2r$ otherwise. In the latter case the signs define a faithful
$\mathbb Z/2\mathbb Z$-grading on $\mathcal C$ independent of
the chosen spherical structure.
\end{theorem}

The proof in Section~\ref{sec:me-mono} shows how the signs on
the simple objects of the center descend to $\mathcal C$.
Conversely, a signed sum of the indicator formulas recovers the
corresponding power of the twist even when some simple objects
have negative dimension. Example~\ref{ex:me-sign-compatibility}
shows why the multiplicativity in~\eqref{eq:me-fusion} is essential.

We now return to the two ingredients in the proof of
\cite[Thm.~1.1]{KOS}. The tensor square decomposition extends to
every integral fusion category of odd dimension. The diagonal
determinant identity~\eqref{eq:me-det-rule} depends on the
associativity constraint even when all simple objects are invertible.

Let $\mathcal C$ be an integral fusion category over $\mathbb C$
with its positive spherical structure and put
$d_Y=\operatorname{FPdim}(Y)$. For a simple object $X$ we define
its \emph{regular polynomial} and \emph{regular determinant} by
\begin{equation}\label{eq:me-regular-det}
 P_X^{\mathcal C}(z)=\prod_{Y\in\operatorname{Irr}(\mathcal C)}
    \det(1-z\mathsf T_{X,Y})^{d_Y},\qquad
 \Delta_{\mathcal C}(X)=\prod_{Y\in\operatorname{Irr}(\mathcal C)}
           \delta_{\mathcal C}(X,Y)^{d_Y}.
\end{equation}
The same formulas extend multiplicatively to direct sums in $X$.
The individual determinant $\delta_{\mathcal C}(X,Y)$ records the
action of the twist on one multiplicity space. The regular
determinant $\Delta_{\mathcal C}(X)$ combines these determinants
with weights $d_Y$. Indeed, for the regular object
$\mathcal R_{\mathcal C}=\bigoplus_{Y\in\operatorname{Irr}(\mathcal C)}
Y^{\oplus d_Y}$ we have
$\Delta_{\mathcal C}(X)=\det\mathsf T_{X,\mathcal R_{\mathcal C}}$
and $P_X^{\mathcal C}(z)=\det(1-z\mathsf T_{X,\mathcal R_{\mathcal C}})$.

A fiber functor $\Phi:\mathcal C\to\operatorname{Vec}$ is a faithful
exact tensor functor to finite-dimensional vector spaces.
Since $Y\mapsto\dim_{\mathbb C}\Phi(Y)$ is a positive dimension
function, $\dim_{\mathbb C}\Phi(Y)=d_Y$. The simple decomposition of
$F_{\mathcal C}I_{\mathcal C}(X)$ therefore gives
$\det\Phi(F_{\mathcal C}(\theta_{I_{\mathcal C}(X)}))
=\Delta_{\mathcal C}(X)$. By Theorem~\ref{thm:me-square-intro}\ref{it:me-ff}
this determinant is one in odd dimension.

For an operator $T$ on an $m$-dimensional vector space, the
\emph{reciprocal characteristic polynomial} is
$\det(1-zT)=z^m\chi_T(z^{-1})$, where
$\chi_T(t)=\det(t\operatorname{id}-T)$. Its constant term is one.
Formula~\eqref{eq:me-regular-poly} of Proposition~\ref{cor:me-rows}
computes $P_X^{\mathcal C}(z)$ from the higher indicators of $X$.
It follows from the indicator formula of Ng and Schauenburg
\cite[Thm.~4.1, p.~44]{NS} by taking the formal logarithm
in~\eqref{eq:me-regular-det}. For $\mathcal C=\operatorname{Rep}(H)$
the trace formula of \cite[\S3.2, Prop., p.~23]{KSZ} identifies
$P_X^{\mathcal C}(z)$ with the reciprocal characteristic polynomial
of the canonical tensor acting on the regular $H^*$-module and $X$
(Proposition~\ref{prop:me-fiber}).

Gelaki, Naidu and Nikshych describe the center of a faithfully
graded fusion category by equivariantizing its relative center with
respect to the neutral component \cite[Thm.~3.5]{GNN}.
Here we study the effect of the grading on the twist of a fixed
induced object. Suppose that $\mathcal C=\bigoplus_{h\in G}\mathcal C_h$ is faithfully
graded by a finite group $G$. Thus the components are nonzero and
$\mathcal C_a\otimes\mathcal C_b\subseteq\mathcal C_{ab}$.
For $L\leq G$ write $\mathcal C_L=\bigoplus_{h\in L}\mathcal C_h$.
Denote by $P^{\mathcal C}_{X,h}$ and $\Delta^{\mathcal C}_{X,h}$ the
products in~\eqref{eq:me-regular-det} restricted to the simple objects
of $\mathcal C_h$. For a simple $X$ of degree $g$ the following
theorem computes the polynomials on the conjugacy class of $g$
and shows that the remaining ones are constant.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:me-component}
Let $\mathcal C$ be an integral fusion category over $\mathbb C$
with a faithful grading by a finite group $G$. Let $X$ be a simple
object of $\mathcal C_g$. For each $Y\in\mathcal C_g$ there is
a natural isomorphism
\begin{equation}\label{eq:me-local-iso}
 \mathcal H_{\mathcal C}(X,Y)\simeq
 \mathcal H_{\mathcal C_{C_G(g)}}(X,Y)
\end{equation}
intertwining the two twist operators. For $h\in G$ one has
\begin{equation}\label{eq:me-component}
 P^{\mathcal C}_{X,h}(z)=
 \begin{cases}
 P^{\mathcal C_{C_G(g)}}_X(z),& h\in\operatorname{Cl}_G(g),\\
 1,&h\notin\operatorname{Cl}_G(g),
 \end{cases}
\end{equation}
where $C_G(g)$ and $\operatorname{Cl}_G(g)$ are the centralizer and
the conjugacy class of $g$, respectively. In particular
\begin{equation}\label{eq:me-component-det}
 \Delta_{\mathcal C}(X)=
 \Delta_{\mathcal C_{C_G(g)}}(X)^{|\operatorname{Cl}_G(g)|}.
\end{equation}
\end{theorem}

The right adjoint used on the right hand side of~\eqref{eq:me-component}
is the one for the Drinfeld center of $\mathcal C_{C_G(g)}$.
For a fusion subcategory, restriction of the end projections
defines the natural transformation $q$ of \cite[\S3.7]{Bur20}.
It is a morphism of Hopf comonads by
\cite[Appendix, Thm.~7.1]{Bur20}.
Using Shimizu's description of the end
\cite[Def.~3.2 and Ex.~4.4]{Shi17}, Proposition~\ref{prop:me-restrict}
gives a natural splitting in the smaller center. For an arbitrary
$X\in\mathcal C$ the summand indexed by the class of $\mathbf1$
is $I_{\mathcal E}(X_{\mathcal E})$, where $X_{\mathcal E}$ is
the largest subobject of $X$ in the fusion subcategory $\mathcal E$.
For any spherical structure this yields the factorization
\eqref{eq:me-class-poly}. Only this first summand contributes
to~\eqref{eq:me-local-iso}. More generally, for each
$h\in\operatorname{Cl}_G(g)$ the component polynomial is a power
of the regular polynomial of $X$ in the fusion subcategory
generated by $X$ (Corollary~\ref{cor:me-generated}).

We next consider the following analogue of the diagonal case of
the determinant identity in \cite[Lem.~3.1]{KOS},
\begin{equation}\label{eq:me-det-rule}
 \delta_{\mathcal C}(X,Y\otimes Y)=
              \delta_{\mathcal C}(X,Y)^{2d_Y}.
\end{equation}
In \cite[Lem.~3.1]{KOS} the two variables are an $H$-module and
an $H^*$-module. In~\eqref{eq:me-det-rule} both belong to
$\mathcal C$. Proposition~\ref{prop:me-fiber} identifies the
regular products only. In particular it gives no identification
of the individual factors in~\eqref{eq:me-space}.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:me-square-intro}
Let $\mathcal C$ be a complex integral fusion category of odd
Frobenius--Perron dimension, with its positive spherical structure.
\begin{enumerate}
\item\label{it:me-square} The regular object of $\mathcal C$ has the decomposition
\begin{equation}\label{eq:me-square}
 \mathcal R_{\mathcal C}=
 \bigoplus_{Y\in\operatorname{Irr}(\mathcal C)} Y^{\oplus d_Y}
 \simeq \bigoplus_{Y\in\operatorname{Irr}(\mathcal C)}Y\otimes Y .
\end{equation}
\item\label{it:me-diag} If a simple object $X$ satisfies
\eqref{eq:me-det-rule} for every simple $Y$, then
$\Delta^{\mathcal C}_{X,h}=1$ for every component of every faithful
group grading of $\mathcal C$.
\item\label{it:me-ff} If $\mathcal C$ admits a fiber functor, then
$\Delta_{\mathcal E}(X)=1$ for every fusion subcategory
$\mathcal E\subseteq\mathcal C$ and every $X\in\mathcal E$.
\end{enumerate}
\end{theorem}

For a finite group $G$ and a normalized $3$-cocycle $\omega$, let
$\operatorname{Vec}_G^\omega$ be the category of $G$-graded vector
spaces with associator $\omega$. Let $\delta_g$ denote the line
of degree $g$. Put $o(g)=|\langle g\rangle|$ and $r_\omega(g)=\operatorname{ord}
(\operatorname{res}_{\langle g\rangle}[\omega])$. For $|G|$ odd,
Natale proved that $\operatorname{qexp}(\operatorname{Vec}_G^\omega)$
divides $|G|$ if and only if $o(g)r_\omega(g)$ divides $|G|$
for all $g\in G$ \cite[Lem.~5.1, p.~263, Prop.~5.10 and Thm.~5.12, pp.~266--267]{Nat07}.
The same numbers occur in the formula of Ng and Schauenburg
\cite[Thm.~9.2, p.~67]{NS} for the Frobenius--Schur exponent.
We interpret the divisibility by $o(g)r_\omega(g)$ in terms of
the regular determinant of $\delta_g$. The diagonal identity
will require the same divisor in the order of the centralizer.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:me-class-intro}
Let $G$ be a finite group of odd order and let $\omega$ be a
normalized $3$-cocycle on $G$ with values in $\mathbb C^\times$.
For $\mathcal C=\operatorname{Vec}_G^\omega$ and $g\in G$ one has
\begin{enumerate}
\item $\Delta_{\mathcal C}(\delta_g)=1$ if and only if
$o(g)r_\omega(g)$ divides $|G|$.
\item The identity~\eqref{eq:me-det-rule} holds for $X=\delta_g$ and
all simple $Y$ if and only if $o(g)r_\omega(g)$ divides $|C_G(g)|$.
\end{enumerate}
For every odd prime $p$ there is an example of order $p^3$ for
which all the regular determinants are one and the diagonal
identity fails. The least dimension of such an example among
all complex integral fusion categories of odd dimension is $27$.
\end{theorem}

For groups of odd cube-free order, Theorem~\ref{thm:me-cubefree}
expresses the difference between the two conditions in terms of
Sylow subgroups. We prove in Theorem~\ref{thm:me-minimum-63}
that the least dimension in Theorem~\ref{thm:me-class-intro}
increases to $63$ if the category is required to be nonpointed.
Our example of dimension $63$ has trivial component determinants
for every faithful group grading. The same number is the least
odd cube-free dimension for a pointed example.

\section{Preliminaries}\label{sec:me-pre}

Throughout this paper we consider $\Bbbk=\mathbb C$. All categories
and functors are $\Bbbk$-linear. A fusion category is a finite
semisimple rigid tensor category with simple unit $\mathbf1$.
We denote by $\operatorname{Irr}(\mathcal C)$ a set of representatives
of the isomorphism classes of simple objects of $\mathcal C$, and
put $[V:X]=\dim_{\mathbb C}\operatorname{Hom}_{\mathcal C}(X,V)$
for $X$ simple. The Frobenius--Perron dimension of $X$ is the
spectral radius of its multiplication matrix in the Grothendieck
ring. We use the notation
\begin{equation}\label{eq:me-fp}
 d_X=\operatorname{FPdim}(X),\qquad
 \operatorname{FPdim}(\mathcal C)
  =\sum_{X\in\operatorname{Irr}(\mathcal C)}d_X^2 .
\end{equation}
We say that $\mathcal C$ is integral if every $d_X$ is an integer.
A pivotal structure is a monoidal natural isomorphism $j$ from the
identity functor to the double left dual functor. It is spherical if
the left and right pivotal traces coincide. We denote the corresponding
dimension by $\dim(X)$ and the sum of its squares over the simple
objects by $\dim(\mathcal C)$. We use $\operatorname{Tr}$ for the
ordinary trace on a vector space and $\operatorname{tr}$ for the
pivotal trace. A fusion category is pseudo-unitary if its global dimension is its
Frobenius--Perron dimension. In that case it admits a unique
spherical structure for which $\dim(X)=d_X$ for all $X$. In particular
this applies to integral fusion categories
\cite[Prop.~9.5.1 and Cor.~9.6.6]{EGNO}. Unless a spherical
structure is specified, we use the positive one in the
pseudo-unitary case. In Section~\ref{sec:me-mono} we allow
an arbitrary spherical structure throughout.

\subsection{The exponents of a Hopf algebra}\label{sub:hopf-defs}
For a finite group $G$, its exponent $\exp(G)$ is the least common
multiple of the orders $o(g)$ of its elements. This is the exponent of
the group algebra $\mathbb C G$ by \cite[Prop.~2.2(2)]{EG99}.

Let $H$ be a finite-dimensional Hopf algebra with antipode $S_H$,
counit $\varepsilon$ and unit map $\eta$. Denote the iterated
coproduct and multiplication with $r$ factors by $\Delta_r$ and
$\mu_r$, respectively. Both maps are the identity for $r=1$.
Following Etingof and Gelaki \cite[Def.~2.1]{EG99}, we define the
\emph{exponent} $\exp(H)$ to be the least positive integer $r$ for which
\begin{equation}\label{eq:me-eg}
 \mu_r(\operatorname{id}\otimes S_H^{-2}\otimes\cdots
        \otimes S_H^{-2(r-1)})\Delta_r=\eta\varepsilon ,
\end{equation}
and put $\exp(H)=\infty$ if no such integer exists.
The \emph{Sweedler power} $P_r$ is $\mu_r\Delta_r$. If $H$ is
semisimple then $S_H^2=\operatorname{id}$ by
\cite[Cor.~9.6.7]{EGNO}, and the defining condition~\eqref{eq:me-eg}
is precisely the condition considered by Kashina
\cite[Rem.~4.1]{EG99}, \cite[Eq.~(1.2)]{KOS},
\begin{equation}\label{eq:me-kashina}
 P_r(h)=\sum h_{(1)}\cdots h_{(r)}
       =\varepsilon(h)1_H\qquad(h\in H).
\end{equation}
Here the lower indices denote the factors of $\Delta_r(h)$.
Following Kashina, Sommerh\"auser and Zhu
\cite[\S3.1, Def. and Prop., p.~21]{KSZ},
the \emph{exponent of a finite-dimensional $H$-module} $M$ for
semisimple $H$ is the least
$r>0$ such that $P_r(h)$ acts as $\varepsilon(h)\operatorname{id}_M$
for every $h\in H$. These authors identify it with the order of the canonical
tensor on $M\otimes H^*_{\rm reg}$, where $H^*_{\rm reg}$ is the
left regular module over the dual Hopf algebra. We recall the argument to
specify the order of the two tensor factors. See also
\cite[Def.~5.1 and the following paragraph, p.~47]{NS}.

Let $\mathcal R=\sum_i a_i\otimes b_i$ be the canonical universal
$R$-matrix of the Drinfeld double $D(H)$, and let
$u=\sum_i S_{D(H)}(b_i)a_i$ be its Drinfeld element.
By \cite[Thm.~2.5(2),(3)]{EG99}, $\exp(H)$ is the order of $u$ and
also the order of $\mathcal R_{21}\mathcal R$, where the subscript
$21$ denotes the flip. The \emph{quasi-exponent} $\operatorname{qexp}(H)$
is the least $r>0$ such that $(1-u^r)^N=0$ for some $N>0$.
It equals $\exp(H)$ if $H$ is semisimple
\cite[Def.~2.1 and Rem.~2.2(1)]{EG02}.

\subsection{The exponent defined by the double braiding}\label{sub:me-braid}
An object of the Drinfeld center $\mathcal Z(\mathcal C)$ is an
object $Z$ of $\mathcal C$ endowed with a half-braiding, i.e., a
natural isomorphism $c_{Z,U}:Z\otimes U\to U\otimes Z$ satisfying
the unit condition and
\begin{equation}\label{eq:me-half}
 c_{Z,U\otimes V}=(\operatorname{id}_U\otimes c_{Z,V})
                      (c_{Z,U}\otimes\operatorname{id}_V).
\end{equation}
We suppress the associativity and unit constraints by coherence.
In the computations with $3$-cocycles we include the associativity
constraints. Morphisms in the center commute with the half-braidings.
Write $F_{\mathcal C}:\mathcal Z(\mathcal C)\to\mathcal C$ for the
forgetful functor and $I_{\mathcal C}$ for its right adjoint.
For $Z$ simple in the center put
\begin{equation}\label{eq:me-branch}
 b_X^{\mathcal C}(Z)=[I_{\mathcal C}(X):Z]
 =\dim_{\mathbb C}\operatorname{Hom}_{\mathcal C}(F_{\mathcal C}Z,X).
\end{equation}
In particular, $b_X^{\mathcal C}(Z)=[F_{\mathcal C}Z:X]$ for $X$
simple. The center is modular when $\mathcal C$ is spherical, and
its Frobenius--Perron dimension is $\operatorname{FPdim}(\mathcal C)^2$
\cite[Thm.~7.16.6 and Cor.~8.20.14]{EGNO}.

Recall that an automorphism $T$ is unipotent if
$(T-\operatorname{id})^N=0$ for some positive integer $N$.
For a finite rigid tensor category $\mathcal C$, the
\emph{quasi-exponent} $\operatorname{qexp}(\mathcal C)$ is the
least positive integer $r$ such that $(c_{W,Z}c_{Z,W})^r$ is
unipotent for all $Z,W\in\mathcal Z(\mathcal C)$
\cite[\S6, p.~655]{Eti}. If $\mathcal C$ is a fusion category,
this power is the identity by \cite[Prop.~6.3(3), p.~656]{Eti}.
Thus the \emph{exponent} of $\mathcal C$ is given by
\begin{equation}\label{eq:me-etingof}
 \operatorname{qexp}(\mathcal C)=\min\{r>0:
 (c_{W,Z}c_{Z,W})^r=\operatorname{id}_{Z\otimes W}
   \ \text{for all }Z,W\in\mathcal Z(\mathcal C)\}.
\end{equation}
The definition~\eqref{eq:me-etingof} is independent of any pivotal
structure. For a finite-dimensional Hopf algebra $H$ we have
$\operatorname{qexp}(\operatorname{Rep}(H))=\operatorname{qexp}(H)$
by \cite[Prop.~6.1, pp.~655--656]{Eti}.

\subsection{The Frobenius--Schur exponent}\label{sub:me-fs}
Let $\mathcal C$ be a spherical fusion category. For a left dual
$X^*$ we use the maps
$\operatorname{ev}_X:X^*\otimes X\to\mathbf1$ and
$\operatorname{coev}_X:\mathbf1\to X\otimes X^*$.
The corresponding right evaluation and coevaluation are denoted by
$\widetilde{\operatorname{ev}}_X$ and
$\widetilde{\operatorname{coev}}_X$, respectively. For instance
$\widetilde{\operatorname{ev}}_X=\operatorname{ev}_{X^*}
(j_X\otimes\operatorname{id}_{X^*})$.

For $r\geq1$ let $E_X^{(r)}$ be the endomorphism of
$\operatorname{Hom}_{\mathcal C}(\mathbf1,X^{\otimes r})$ obtained
by moving the first tensor factor to the last. More explicitly, for
$f:\mathbf1\to X\otimes X^{\otimes(r-1)}$ put
\begin{equation}\label{eq:me-rotate-fs}
 \begin{aligned}
 f^\sharp&=(\operatorname{ev}_X\otimes
       \operatorname{id}_{X^{\otimes(r-1)}})
       (\operatorname{id}_{X^*}\otimes f),\\
 E_X^{(r)}(f)&=(f^\sharp\otimes\operatorname{id}_X)
                     \widetilde{\operatorname{coev}}_X .
 \end{aligned}
\end{equation}
The $r$th Frobenius--Schur indicator is
$\nu_r(X)=\operatorname{Tr}(E_X^{(r)})$, with the convention of
\cite[Defs.~3.1 and 3.2, $b=\mathbf1$]{BJT}.

\Needspace{5\baselineskip}
Following Ng and Schauenburg \cite[Def.~5.1, p.~47]{NS}, we put
\begin{equation}\label{eq:me-fsexp}
 \begin{aligned}
 \operatorname{FSexp}(X)
    &=\min\{r\in\mathbb Z_{>0}:\nu_r(X)=\dim(X)\},\\
 \operatorname{FSexp}(\mathcal C)
    &=\min\{r\in\mathbb Z_{>0}:\nu_r(X)=\dim(X)
                    \text{ for all }X\in\mathcal C\}.
 \end{aligned}
\end{equation}
We use $\min\varnothing=\infty$. Since $\mathcal C$ is spherical,
the left pivotal dimension in \cite[Def.~5.1, p.~47]{NS} is $\dim(X)$.
By additivity it suffices to test the second equality
in~\eqref{eq:me-fsexp} on all simple objects simultaneously.

We use the twist in the center given, after applying $F_{\mathcal C}$,
by the positive curl
\begin{equation}\label{eq:me-curl}
 \theta_Z=(\operatorname{id}_Z\otimes\widetilde{\operatorname{ev}}_Z)
 (c_{Z,Z}\otimes\operatorname{id}_{Z^*})
 (\operatorname{id}_Z\otimes\operatorname{coev}_Z).
\end{equation}
For $Z$ simple we also denote the corresponding scalar by $\theta_Z$.
The order of the twist is the least common multiple of the orders of
these scalars. The indicator formula and the exponent theorem of
Ng and Schauenburg \cite[Thm.~4.1, p.~44, and Thm.~5.5, p.~49]{NS} give
\begin{equation}\label{eq:me-ns}
 \nu_r(X)=\frac{\operatorname{tr}(\theta_{I_{\mathcal C}(X)}^r)}
                     {\dim(\mathcal C)},\qquad
 \operatorname{FSexp}(\mathcal C)=\operatorname{ord}(\theta).
\end{equation}
In particular all twists have finite order. For a pseudo-unitary
category with its positive spherical structure,
$\dim(I_{\mathcal C}(X))=\operatorname{FPdim}(\mathcal C)d_X$ and
\begin{equation}\label{eq:me-object-order}
 \operatorname{FSexp}(X)=
 \operatorname{lcm}_{\,b_X^{\mathcal C}(Z)>0}\operatorname{ord}(\theta_Z).
\end{equation}
Here and below the least common multiple of the empty set is one.
Indeed, for $X\ne0$, by \cite[Prop.~4.5, Eq.~(4.4), pp.~45--46]{NS}
the sum of the positive
weights $d_Z b_X^{\mathcal C}(Z)$ is
$\operatorname{FPdim}(\mathcal C)d_X$. Equality in the triangle
inequality in~\eqref{eq:me-ns}, with positive real sum of this
size, is equivalent to $\theta_Z^r=1$ for every contributing $Z$.
This also gives $\theta_{I_{\mathcal C}(\mathbf1)}=\operatorname{id}$.

For a finite-dimensional semisimple Hopf algebra $H$ over
$\mathbb C$, \cite[Rem.~2.2(1)]{EG02}, \cite[Prop.~6.1, pp.~655--656]{Eti}
and \cite[Cor.~5.7, p.~50]{NS} give
\begin{equation}\label{eq:me-coincide}
 \exp(H)=\operatorname{qexp}(H)
 =\operatorname{qexp}(\operatorname{Rep}(H))
 =\operatorname{FSexp}(\operatorname{Rep}(H)).
\end{equation}
Indeed, for a semisimple Hopf algebra the trace element of \cite[Cor.~5.7, p.~50]{NS}
is the unit \cite[\S5, p.~47, before Def.~5.1]{NS}. Thus the Frobenius--Schur exponent agrees
with $\exp(H)$ by \cite[Thm.~2.5(2)]{EG99}.
Proposition~\ref{prop:me-fiber} gives an operator proof for the object exponent.

\section{The twist on a homogeneous component}\label{sec:me-center}

Let $\mathcal C$ be a spherical fusion category over $\mathbb C$.
By adjunction and semisimplicity the multiplicity space in
\eqref{eq:me-space} is isomorphic to
$\operatorname{Hom}_{\mathcal Z(\mathcal C)}(I_{\mathcal C}(Y),I_{\mathcal C}(X))$.
Here one may use the left adjoint instead of the right adjoint
in the source, since the two adjoints have the same simple
multiplicities. Equivalently, one can dualize the adjunction using
the perfect composition pairing on Hom spaces in a semisimple
category. In particular for $r\in\mathbb Z$,
\begin{equation}\label{eq:me-moments}
 \operatorname{Tr}(\mathsf T_{X,Y}^{r})=
 \sum_{Z\in\operatorname{Irr}(\mathcal Z(\mathcal C))}
 b_X^{\mathcal C}(Z)b_Y^{\mathcal C}(Z)\theta_Z^r .
\end{equation}
In fact each scalar $\theta_Z$ occurs with the indicated multiplicity.
Thus the determinants are multiplicative on direct sums in either
variable. Our convention uses the curl~\eqref{eq:me-curl}. For a simple
central label this is the inverse of the one-strand rotation in
\cite[Def.~3.1 and Prop.~3.3(4)]{BJT}.

\Needspace{5\baselineskip}
\begin{proposition}\label{cor:me-rows}
Let $\mathcal C$ be a pseudo-unitary fusion category over $\mathbb C$
with its positive spherical structure. For any object $X$ and
$r\geq1$ one has
\begin{align}
 \operatorname{FPdim}(\mathcal C)\nu_r(X)
   &=\sum_{Y\in\operatorname{Irr}(\mathcal C)}
               d_Y\operatorname{Tr}(\mathsf T_{X,Y}^r),\label{eq:me-ind}\\
 \operatorname{FSexp}(X)&=\operatorname{ord}(\mathsf T_{X,X})
   =\operatorname{lcm}_{Y\in\operatorname{Irr}(\mathcal C)}
       \operatorname{ord}(\mathsf T_{X,Y}).\label{eq:me-row}
\end{align}
We assign order one to the automorphism of a zero space.
If $\mathcal C$ is integral, then in $\mathbb C[[z]]$ one has
\begin{equation}\label{eq:me-regular-poly}
 P_X^{\mathcal C}(z)=
 \exp\left(-\operatorname{FPdim}(\mathcal C)
           \sum_{r\geq1}\frac{\nu_r(X)}r z^r\right).
\end{equation}
\end{proposition}
\begin{proof}
Multiply~\eqref{eq:me-moments} by $d_Y$ and sum over the simple
objects $Y$. Since $\sum_Y d_Y b_Y^{\mathcal C}(Z)=d_Z$, the sum
is $\operatorname{tr}(\theta_{I_{\mathcal C}(X)}^r)$. This proves
\eqref{eq:me-ind} by the indicator formula~\eqref{eq:me-ns}.
The scalar $\theta_Z$ occurs on $\mathcal H_{\mathcal C}(X,X)$
whenever $b_X^{\mathcal C}(Z)>0$, with multiplicity
$b_X^{\mathcal C}(Z)^2$ contributed by $Z$. Now
\eqref{eq:me-object-order} gives~\eqref{eq:me-row}. Taking the formal
logarithm of~\eqref{eq:me-regular-det} and using~\eqref{eq:me-ind}
gives~\eqref{eq:me-regular-poly}.
\end{proof}

\subsection{Restriction of an induced object}\label{sub:me-restrict}
For the first construction let $\mathcal C$ be a finite tensor
category over $\mathbb C$, that is, a rigid abelian tensor category
with simple unit, exact tensor products and underlying abelian category
equivalent to finite-dimensional modules over a finite-dimensional
algebra. Let $\mathcal E$ be a full tensor subcategory closed under
subquotients and finite direct sums. For $A\in\mathcal C$ denote by $A_{\mathcal E}$
the largest subobject of $A$ in $\mathcal E$. This is Shimizu's
$t_{\mathcal E}(A)$ \cite[\S4.3, p.~2355, before (4.8)]{Shi17}.
The functor $t_{\mathcal E}$ is right adjoint to the inclusion.
For $V\in\mathcal E$ rigidity gives
\begin{equation*}\tag{\thesection.4a}\label{eq:me-tensor-part}
 (A\otimes V)_{\mathcal E}\simeq A_{\mathcal E}\otimes V,\qquad
 (V\otimes A)_{\mathcal E}\simeq V\otimes A_{\mathcal E}.
\end{equation*}
Indeed, for $W\in\mathcal E$, maps $W\to A\otimes V$ correspond
to maps $W\otimes V^*\to A$, which factor uniquely through
$A_{\mathcal E}$. The other formula uses the right dual.

For $Z\in\mathcal Z(\mathcal C)$ put $A=F_{\mathcal C}Z$. Restrict
the half-braiding to objects of $\mathcal E$ and apply
\eqref{eq:me-tensor-part}. This gives a functor
$Z\mapsto Z_{\mathcal E}$ to $\mathcal Z(\mathcal E)$ with
$F_{\mathcal E}(Z_{\mathcal E})=A_{\mathcal E}$, as in
\cite[Lem.~4.11, p.~37]{FLP25}. The subobject is taken in
$\mathcal C$. It need not be stable under half-braidings against
objects outside $\mathcal E$.

Suppose now that $\mathcal C$ is a spherical fusion category and
give $\mathcal E$ the induced spherical structure. Put
$B=A_{\mathcal E}$ and let $i:B\to A$ and $p:A\to B$ be the canonical
inclusion and projection. Naturality in the second variable gives
\begin{equation*}\tag{\thesection.4b}\label{eq:me-partial}
 (p\otimes\operatorname{id}_A)c_{Z,A}(i\otimes\operatorname{id}_A)
 =(\operatorname{id}_B\otimes i)c_{Z_{\mathcal E},B}
     (\operatorname{id}_B\otimes p).
\end{equation*}
Take the right pivotal partial trace over $A$. By~\eqref{eq:me-curl}
the left side gives $pF_{\mathcal C}(\theta_Z)i$. On the right
the traced factors compose to $pi=\operatorname{id}_B$, giving
$F_{\mathcal E}(\theta_{Z_{\mathcal E}})$. Thus restriction
preserves the twist.

Partition $\operatorname{Irr}(\mathcal C)$ into equivalence classes
$\Omega$ for the relation generated by $U\sim W$ if $W$ is a
summand of $V\otimes U$ for some $V\in\mathcal E$. Write
$\Omega_0=\operatorname{Irr}(\mathcal E)$ for the class of $\mathbf1$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:me-restrict}
Let $\mathcal E$ be a fusion subcategory of a fusion category
$\mathcal C$ over $\mathbb C$. For every $X\in\mathcal C$ the
counit induces a naturally split epimorphism
\begin{equation}\label{eq:me-central}
 (I_{\mathcal C}(X))_{\mathcal E}\longrightarrow
 I_{\mathcal E}(X_{\mathcal E})\qquad\text{in }\mathcal Z(\mathcal E).
\end{equation}
It is the projection onto $\Omega_0$ in a natural decomposition
\begin{equation*}\tag{\thesection.5a}\label{eq:me-classes}
 \begin{aligned}
 (I_{\mathcal C}(X))_{\mathcal E}&\simeq\bigoplus_\Omega B_\Omega(X),\\
 F_{\mathcal E}B_\Omega(X)&\simeq
 \bigoplus_{U\in\Omega}(U\otimes X\otimes U^*)_{\mathcal E}.
 \end{aligned}
\end{equation*}
Suppose further that $\mathcal C$ is spherical, with the induced
structure on $\mathcal E$. For $Y\in\mathcal E$ write
$\mathsf T_\Omega$ for the restriction of $\mathsf T^{\mathcal C}_{X,Y}$
to $\operatorname{Hom}_{\mathcal E}(Y,F_{\mathcal E}B_\Omega(X))$.
These spaces are invariant and
\begin{equation*}\tag{\thesection.5b}\label{eq:me-class-poly}
 \det(1-z\mathsf T^{\mathcal C}_{X,Y})=
 \det(1-z\mathsf T^{\mathcal E}_{X_{\mathcal E},Y})
 \prod_{\Omega\ne\Omega_0}\det(1-z\mathsf T_\Omega).
\end{equation*}
The first factor is the entire polynomial if and only if
\begin{equation}\label{eq:me-missing}
 \operatorname{Hom}_{\mathcal C}(Y,U\otimes X\otimes U^*)=0
 \qquad\text{for every simple }U\notin\mathcal E.
\end{equation}
\end{proposition}
\begin{proof}
Write $\varepsilon_X:F_{\mathcal C}I_{\mathcal C}(X)\to X$ for
the counit. The adjoint of $t_{\mathcal E}(\varepsilon_X)$ is
\eqref{eq:me-central}. For $U\in\mathcal C$ let $p_U$ correspond
by rigidity to the composite
\begin{equation}\label{eq:me-projcomp}
 F_{\mathcal C} I_{\mathcal C}(X)\otimes U
  \xrightarrow{c_{I_{\mathcal C}(X),U}}
 U\otimes F_{\mathcal C} I_{\mathcal C}(X)
  \xrightarrow{\operatorname{id}_U\otimes\varepsilon_X}
 U\otimes X .
\end{equation}
By \cite[Def.~3.2, (3.5)--(3.8) and Ex.~4.4]{Shi17} these are
the projections of the end
$\int_{U\in\mathcal C}U\otimes X\otimes U^*$, and they give
the isomorphism
\begin{equation}\label{eq:me-projiso}
 (p_U)_U:F_{\mathcal C}I_{\mathcal C}(X)
 \xrightarrow{\ \sim\ }
 \bigoplus_{U\in\operatorname{Irr}(\mathcal C)} U\otimes X\otimes U^*.
\end{equation}
For a morphism $f:U\to W$ dinaturality means that
$(f\otimes\operatorname{id}_X\otimes\operatorname{id}_{U^*})p_U
=(\operatorname{id}_W\otimes\operatorname{id}_X\otimes f^*)p_W$.
Taking for $f$ the simple summand projections shows that $p_U$
depends only on the coordinates for those summands.

Using $(V\otimes U)^*=U^*\otimes V^*$, one obtains
\begin{equation*}\tag{\thesection.8a}\label{eq:me-half-end}
 (\operatorname{id}_V\otimes p_U)c_{I_{\mathcal C}(X),V}
 =(\operatorname{id}_{V\otimes U\otimes X\otimes U^*}\otimes
 \operatorname{ev}_V)(p_{V\otimes U}\otimes\operatorname{id}_V).
\end{equation*}
Indeed, taking mates in $U$ reduces this to~\eqref{eq:me-half}
and~\eqref{eq:me-projcomp}. If $V\in\mathcal E$ and $U\in\Omega$,
all constituents of $V\otimes U$ lie in $\Omega$. Thus the class
projectors in~\eqref{eq:me-projiso} commute with the half-braidings
against $\mathcal E$. Applying $t_{\mathcal E}$ gives
\eqref{eq:me-classes} in $\mathcal Z(\mathcal E)$.

For $U\in\Omega_0$ the corresponding term is
$U\otimes X_{\mathcal E}\otimes U^*$ by~\eqref{eq:me-tensor-part}.
By centrality and~\eqref{eq:me-projcomp} the $U$-projection of
\eqref{eq:me-central} is $t_{\mathcal E}(p_U)$. Hence the map
identifies $B_{\Omega_0}(X)$ with $I_{\mathcal E}(X_{\mathcal E})$
and vanishes on the other summands. The inclusion of this summand
gives the natural section. For $X\in\mathcal E$ the underlying map
is $t_{\mathcal E}(q_X)$ for the restriction of end projections
in \cite[\S3.7 and Appendix, Thm.~7.1]{Bur20}.

Every map from $Y\in\mathcal E$ factors through the
$\mathcal E$-part. Apply $\operatorname{Hom}_{\mathcal E}(Y,-)$
to the underlying decomposition~\eqref{eq:me-classes}. By
\eqref{eq:me-partial} and naturality of the twist the projections
intertwine the twists. This proves~\eqref{eq:me-class-poly}.
Each determinant has degree equal to the dimension of its space
by invertibility, proving the last assertion.
\end{proof}

\noindent\emph{The role of semisimplicity.}
Let $\mathcal E\subseteq\mathcal C$ now be finite tensor categories
over $\mathbb C$ as at the start of this subsection. For $X\in\mathcal E$,
dualizing \cite[Lem.~4.8]{Shi17} with coefficient
$ {}^*X$ (the right dual) gives an epimorphism of ends
$F_{\mathcal C}I_{\mathcal C}(X)\to F_{\mathcal E}I_{\mathcal E}(X)$
in $\mathcal C$, since $(U\otimes{}^*X\otimes{}^*U)^*\simeq U\otimes X\otimes U^*$.
Here the inclusion preserves ends since it has a left adjoint, obtained
by duality from $t_{\mathcal E}$. The case $X=\mathbf1$ is \cite[Lem.~4.9]{Shi17}.
For fusion categories $t_{\mathcal E}$ is exact and the restricted
map is \eqref{eq:me-central}. In general it is only left exact.

For example, take the Sweedler Hopf algebra $H$ over $\mathbb C$ with
$g^2=1$, $x^2=0$, $gx=-xg$, $\Delta(g)=g\otimes g$ and
$\Delta(x)=x\otimes g+1\otimes x$ as in \cite[Ex.~3.15]{Shi17}.
Let $\mathcal C=\operatorname{Rep}(H)$ and
$\mathcal E=\operatorname{Rep}(H/(x))$. For $X=\mathbf1$ the map of ends is
$H_{\rm ad}\to H/(x)$, the quotient, since the canonical action on
$\mathcal E$ is through this quotient \cite[\S3.7, (3.23)--(3.24)]{Shi17}.
In fact the regular $H/(x)$-module detects every element of the quotient.
On $H_{\rm ad}$, the adjoint representation of $H$, the generator $x$ acts by $a\mapsto(xa-ax)g$, sending $g$ to $2x$ and killing
$1,x,gx$. A module belongs to $\mathcal E$ precisely when $x$ acts by zero.
Since $gx=-xg$, the kernel of this action is $g$-stable. Hence
\begin{equation*}\tag{\thesection.8b}\label{eq:me-sweedler}
 (H_{\mathrm{ad}})_{\mathcal E}=\operatorname{span}_{\mathbb C}\{1,x,gx\},
 \qquad \operatorname{im}\big((H_{\mathrm{ad}})_{\mathcal E}\to H/(x)\big)
 =\mathbb C\overline{1}.
\end{equation*}
Thus the restricted map has rank one although its target has dimension two.

With pivot $g$ even the divisibility in~\eqref{eq:me-class-poly}
fails for $X=Y=\mathbf1$. The invariants of $H_{\rm ad}$ are
spanned by $1$, whereas the adjoint representation of $H/(x)$
is trivial of dimension two. Both induced twists are the identity
by the counit calculation in~\eqref{eq:me-curl-unit}, which uses
only pivotality and adjunction. The two polynomials are $1-z$
and $(1-z)^2$, respectively.

\subsection{Proof of Theorem~\ref{thm:me-component}}
Apply Proposition~\ref{prop:me-restrict} to
$\mathcal E=\mathcal C_{C_G(g)}$. If $U$ is simple of degree $s$,
then $U\otimes X\otimes U^*$ has degree $sgs^{-1}$.
For $Y\in\mathcal C_g$ the Hom space in~\eqref{eq:me-missing}
therefore vanishes unless $s\in C_G(g)$. The surjection in the
proof of Proposition~\ref{prop:me-restrict} is an isomorphism
in this case. This proves~\eqref{eq:me-local-iso}.

Let $Z$ be a simple object of $\mathcal Z(\mathcal C)$ and write
$F_{\mathcal C}Z=\bigoplus_{h\in G} Z_h$ according to the given
grading. If $0\ne U\in\mathcal C_s$, the half-braiding restricts to
isomorphisms
\begin{equation}\label{eq:me-grade}
 Z_h\otimes U \simeq U\otimes Z_{s^{-1}hs}\qquad(h\in G).
\end{equation}
The direct sum over each conjugacy class is stable under every
half-braiding. It therefore defines a central summand of $Z$.
Simplicity implies that exactly one such summand is nonzero.
By faithfulness of the grading, \eqref{eq:me-grade} gives the same
Frobenius--Perron dimension for all components in this class.

If $b_X^{\mathcal C}(Z)>0$, this class is $\operatorname{Cl}_G(g)$.
Consequently $\mathcal H_{\mathcal C}(X,Y)=0$ for every simple $Y$
of degree outside this class. For $h\in\operatorname{Cl}_G(g)$,
\begin{equation}\label{eq:me-weight}
 \sum_{Y\in\operatorname{Irr}(\mathcal C_h)}d_Y b_Y^{\mathcal C}(Z)
   =\frac{d_Z}{|\operatorname{Cl}_G(g)|}.
\end{equation}
Combining~\eqref{eq:me-weight} with~\eqref{eq:me-moments}
and~\eqref{eq:me-ns} gives
\begin{equation}\label{eq:me-cl-log}
 \log P^{\mathcal C}_{X,h}(z)=
 -\frac{\operatorname{FPdim}(\mathcal C)}{|\operatorname{Cl}_G(g)|}
       \sum_{r\geq1}\frac{\nu_r(X)}r z^r.
\end{equation}
By \cite[Thm.~3.5.2]{EGNO} the homogeneous components have equal
Frobenius--Perron dimension. Hence the coefficient of the series
on the right hand side of~\eqref{eq:me-cl-log}, apart from its sign,
is $\operatorname{FPdim}(\mathcal C_{C_G(g)})$. The object $X$
belongs to this fusion subcategory. The inclusion is full and
preserves the positive spherical structures. Thus the rotation
in~\eqref{eq:me-rotate-fs} and its trace are unchanged under the
inclusion. Applying~\eqref{eq:me-regular-poly} to
$\mathcal C_{C_G(g)}$ proves~\eqref{eq:me-component}.

If $T$ is an automorphism of a vector space of dimension $m$,
the coefficient of $z^m$ in $\det(1-zT)$ is $(-1)^m\det(T)$.
Thus the signed leading coefficients in~\eqref{eq:me-component}
give the corresponding component determinants. Multiplication over
the elements of $G$ gives~\eqref{eq:me-component-det}.\hfill$\square$

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:me-generated}
Let $\mathcal C$ be an integral fusion category over $\mathbb C$
faithfully graded by a finite group $G$, and let $X\in\mathcal C_g$
be simple. Denote by $\langle X\rangle$ the smallest fusion
subcategory containing $X$. If $h\in\operatorname{Cl}_G(g)$, then
\begin{equation}\label{eq:me-gen-pow}
 P^{\mathcal C}_{X,h}(z)=
 \left(P_X^{\langle X\rangle}(z)\right)^{
 [\mathcal C_{C_G(g)}:\langle X\rangle]}.
\end{equation}
The same identity holds for the corresponding determinants.
\end{corollary}
\begin{proof}
For fusion subcategories $\mathcal A\subseteq\mathcal B$ of an
integral fusion category, the index
$[\mathcal B:\mathcal A]=\operatorname{FPdim}(\mathcal B)/
\operatorname{FPdim}(\mathcal A)$ is a rational algebraic integer
by \cite[Thm.~7.17.6]{EGNO}. In particular it is an integer.
Use~\eqref{eq:me-regular-poly} for $\langle X\rangle$ and
$\mathcal C_{C_G(g)}$ and apply Theorem~\ref{thm:me-component}.
\end{proof}

\subsection{An additional restriction on the individual spectra}
\Needspace{5\baselineskip}
\begin{proposition}\label{prop:me-period}
Let $\mathcal C$ be a complex pseudo-unitary fusion category with
a faithful grading by a finite group $G$. Suppose $Y$ is simple of
degree $h$ and $X\in\mathcal C$. Then
\begin{equation}\label{eq:me-period}
 \det(1-z\mathsf T_{X,Y})\in\mathbb C[z^{o(h)}].
\end{equation}
\end{proposition}
\begin{proof}
Let $W$ be the central object whose underlying object is a direct
sum of $|G|$ copies of $\mathbf1$, indexed by $G$. Its half-braiding
with an object of degree $s$ sends the summand indexed by $a$ to
the summand indexed by $as$. This satisfies~\eqref{eq:me-half},
and $\theta_W=\operatorname{id}_W$. Rigidity and adjunction give
\begin{equation}\label{eq:me-projection}
 W\otimes I_{\mathcal C}(X)
 \simeq I_{\mathcal C}(F_{\mathcal C}(W)\otimes X)
 \simeq I_{\mathcal C}(X)^{\oplus|G|}.
\end{equation}
Indeed, applying $\operatorname{Hom}_{\mathcal Z(\mathcal C)}(Z,-)$
to the first object gives
$\operatorname{Hom}_{\mathcal C}(F_{\mathcal C}(W^*\otimes Z),X)$,
which represents the middle object by rigidity.
On the multiplicity space of $Y$, balancing expresses the twist
on the left of~\eqref{eq:me-projection} as $R_h\otimes\mathsf T_{X,Y}$,
where $R_h$ is right translation on $\mathbb C[G]$. The other
half-braiding crosses copies of the unit and is trivial.
Taking traces of the $r$th powers on the two sides gives
\begin{equation}\label{eq:me-period-tr}
 |G|\operatorname{Tr}(\mathsf T_{X,Y}^r)
    =\operatorname{Tr}(R_h^r)\operatorname{Tr}(\mathsf T_{X,Y}^r).
\end{equation}
The trace of $R_h^r$ is zero unless $o(h)$ divides
$r$. Taking the logarithm of the polynomial in~\eqref{eq:me-period}
proves the assertion.
\end{proof}

\subsection{Comparison with the canonical tensor}
Let $M$ be a left $H$-module and let $V$ be a right $H$-comodule,
with coaction $v\mapsto\sum v_{(0)}\otimes v_{(1)}$. Consider
\begin{equation}\label{eq:hmt-operator}
 T_{V,M}(v\otimes m)=\sum v_{(0)}\otimes v_{(1)}m .
\end{equation}
This map occurs, with the factors interchanged, in the proof of
\cite[Prop.~1.2, p.~3971]{Proc}. It is the action of the flipped
canonical tensor of~\cite[Eqs.~(2.1)--(2.3)]{KOS}.

The canonical tensor formula for the module exponent is due to
Kashina, Sommerh\"auser and Zhu \cite[\S3.1, Prop., p.~21]{KSZ}.
The polynomial identity~\eqref{eq:me-hopf-pol} follows by comparing
their trace formula~\eqref{eq:me-hopf-ind}
\cite[\S3.2, Prop., p.~23]{KSZ} with~\eqref{eq:me-regular-poly}.
For the corresponding trace on the induced module over the double,
see \cite[\S6.4, Cor., p.~48]{KSZ} and
\cite[Thm.~4.1 and Rem.~5.8]{NS}. We give the calculation to
specify the order of the factors and the direction of rotation.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:me-fiber}
Let $H$ be a finite-dimensional semisimple Hopf algebra over
$\mathbb C$. Regard the left regular $H^*$-module $V=H^*_{\rm reg}$
as a right $H$-comodule. For any finite-dimensional left $H$-module
$M$ one has
\begin{equation}\label{eq:me-hopf-pol}
 P_M^{\operatorname{Rep}(H)}(z)=\det(1-zT_{V,M}),\qquad
 \operatorname{FSexp}(M)=\operatorname{ord}(T_{V,M}).
\end{equation}
This order is the exponent of $M$ defined after~\eqref{eq:me-kashina}.
\end{proposition}
\begin{proof}
We first recall why the character of the regular $H^*$-module is
$(\dim H)\Lambda$, where $\Lambda$ is the integral of $H$ normalized
by $\varepsilon(\Lambda)=1$. Write $A=H^*$, and let $\rho$ be a
representation of $A$ on $U$. On $U\otimes A$ the map
$Q(u\otimes a)=\sum\rho(a_{(1)})u\otimes a_{(2)}$ conjugates
$1\otimes L_x$ to $\sum\rho(x_{(1)})\otimes L_{x_{(2)}}$, where
$L_x$ denotes left multiplication by $x$. Its inverse uses
$S_A^{-1}(a_{(1)})$ in place of $a_{(1)}$.
In a basis of $U$ the blocks of these maps in $\operatorname{End}(A)$ satisfy
\begin{equation}\label{eq:me-qblocks}
 \sum_j(Q^{-1})_{jk}Q_{ij}(a)
   =\sum \rho_{ik}(a_{(1)}S_A^{-1}(a_{(2)}))a_{(3)}
   =\delta_{ik}a ,
\end{equation}
since $S_A^{-1}=S_A$. Taking the trace of each block of
$Q(1\otimes L_x)Q^{-1}$ and using cyclicity gives
$\sum\rho(x_{(1)})\chi_V(x_{(2)})=\chi_V(x)\operatorname{id}_U$.
Taking $\rho$ faithful shows that $\chi_V$ is a left integral in
$A^*=H$. Its counit is $\dim H$.

Coassociativity gives $T_{V,M}^r(v\otimes m)=
\sum v_{(0)}\otimes P_r(v_{(1)})m$. Taking the trace first over $V$
and then over $M$ gives
\begin{equation}\label{eq:me-hopf-ind}
 \operatorname{Tr}(T_{V,M}^r)=
 (\dim H)\chi_M(P_r(\Lambda))=(\dim H)\nu_r(M).
\end{equation}
Indeed, $\Lambda$ acts on $M^{\otimes r}$ by the projection onto
the invariant subspace. The left cyclic permutation on this subspace
is~\eqref{eq:me-rotate-fs}, as in \cite[\S2.3, Cor., p.~17]{KSZ}. The trace of the permutation composed
with the projection is $\chi_M(P_r(\Lambda))$, by contracting the
successive matrix indices. Now apply~\eqref{eq:me-regular-poly}.

The canonical tensor on $V\otimes M$ is invertible and of finite
order by~\eqref{eq:me-kashina} and \cite[Thm.~4.3]{EG99}.
The trace in~\eqref{eq:me-hopf-ind} equals $(\dim H)(\dim M)$
precisely when $T_{V,M}^r$ is the identity. The regular representation
of $H^*$ is faithful. In dual bases the $r$th power of the canonical
tensor acting on $V\otimes M$ is $\sum_i e^i\otimes P_r(e_i)$,
where $e_i$ is a basis of $H$. This proves the assertion about the
exponent of $M$.
\end{proof}

\section{Tensor squares in odd dimension}\label{sec:me-arithmetic}

\subsection{Proof of Theorem~\ref{thm:me-square-intro}\ref{it:me-square}}

We adapt the argument of Kashina, Oseledets and Sommerh\"auser
\cite[Lem.~5.1 and Prop.~5.2]{KOS}. The forgetful functor from
the Drinfeld center supplies the map on Grothendieck algebras
needed in their proof.

Write $K(\mathcal C)=\mathbb C\otimes_{\mathbb Z} K_0(\mathcal C)$
for the complexified Grothendieck algebra. This algebra is semisimple, since
in its left regular representation the matrices of the simple basis
are closed under conjugate transpose. Duality extends to a
linear anti-involution of this algebra. We first show that the
only simple matrix block fixed by duality is the block of the
Frobenius--Perron dimension character.

The forgetful homomorphism
$K(\mathcal Z(\mathcal C))\to Z(K(\mathcal C))$ is surjective by
\cite[Lem.~9.3.10]{EGNO} and commutes with duality. Both algebras
are commutative and semisimple. Consequently the characters of
$Z(K(\mathcal C))$ form a duality-stable subset of the characters
of $K(\mathcal Z(\mathcal C))$. Since the forgetful functor
preserves Frobenius--Perron dimensions, the Drinfeld center
$\mathcal Z(\mathcal C)$ is integral.
It has odd dimension $\operatorname{FPdim}(\mathcal C)^2$, so
its only self-dual simple object is the unit by
\cite[Cor.~8.2(ii), p.~62]{NS}. Thus the trace of duality on its
complexified Grothendieck ring is one, as seen in the simple basis.
Computing the same trace in the basis of primitive idempotents
shows that just one character is fixed. The dimension character
of $K(\mathcal C)$ is fixed and is one-dimensional. This proves
the assertion about the blocks.

For any $x\in K(\mathcal C)$ consider the linear map $y\mapsto xy^*$.
The exchanged blocks give zero contribution to its trace. On the
remaining block its trace is $\operatorname{FPdim}(x)$, where the
dimension character is extended linearly. Let $\tau$ denote the
coefficient of the unit. Computing the same trace in the simple
basis gives
\begin{equation}\label{eq:me-square-trace}
 \operatorname{FPdim}(x)
 =\sum_{U\in\operatorname{Irr}(\mathcal C)}
      \tau([U^*]x[U^*])
 =\tau\left(x\sum_{U\in\operatorname{Irr}(\mathcal C)}[U]^2\right).
\end{equation}
The second equality follows from $\tau(ab)=\tau(ba)$ and reindexing
by duality. Since $\operatorname{FPdim}(x)=\tau(x[\mathcal R_{\mathcal C}])$
and $\tau(ab)$ pairs the simple basis with its dual, the tensor
square decomposition~\eqref{eq:me-square} follows.
\hfill$\square$

\subsection{Proof of Theorem~\ref{thm:me-square-intro}\ref{it:me-diag} and \ref{it:me-ff}}
Let $\mathcal C$ have a faithful grading by $G$. The order of $G$
is odd by \cite[Thm.~3.5.2]{EGNO}. The squaring map on the elements
of $G$ is bijective, since it is inverted by raising to the power
$(|G|+1)/2$. Comparing the components of degree $h^2$ in
\eqref{eq:me-square} gives
\begin{equation}\label{eq:me-square-h}
 \bigoplus_{Y\in\operatorname{Irr}(\mathcal C_h)}Y\otimes Y
   \simeq
 \bigoplus_{U\in\operatorname{Irr}(\mathcal C_{h^2})}U^{\oplus d_U}.
\end{equation}
Applying $\delta_{\mathcal C}(X,-)$ to~\eqref{eq:me-square-h} and
using~\eqref{eq:me-det-rule} yields
\begin{equation}\label{eq:me-det-square}
 \Delta^{\mathcal C}_{X,h^2}=(\Delta^{\mathcal C}_{X,h})^2.
\end{equation}
Suppose $X\in\mathcal C_g$. By Theorem~\ref{thm:me-component},
the component determinants are one off $\operatorname{Cl}_G(g)$
and have a common value on this class. For $h\in\operatorname{Cl}_G(g)$
the left hand side of~\eqref{eq:me-det-square} is therefore one
or this common value. The order of the twist is odd by
\cite[Thm.~5.5, p.~49, and Thm.~8.4, p.~63]{NS}. In both cases the common value
is one. This proves part~\ref{it:me-diag}.

For part~\ref{it:me-ff}, the restriction of a fiber functor on
$\mathcal C$ to any fusion subcategory $\mathcal E$ is again a
fiber functor. By \cite[Thms.~5.3.12 and 7.17.6]{EGNO}
the category $\mathcal E$ is tensor equivalent to the category of
representations of a semisimple Hopf algebra of odd dimension. The
positive spherical structures agree under this equivalence. Taking
signed leading coefficients in~\eqref{eq:me-hopf-pol} and applying
\cite[Prop.~5.4]{KOS} proves part~\ref{it:me-ff}.\hfill$\square$

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:me-det}
Let $\mathcal C$ be a complex integral fusion category of odd
dimension. All the regular determinants of all fusion subcategories
are one if and only if $\Delta_{\langle X\rangle}(X)=1$ for every
simple $X\in\mathcal C$. These equivalent conditions imply the
triviality of all the component determinants in every faithful
group grading of $\mathcal C$.
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:me-generated} to a fusion subcategory
with the trivial grading, and then to $\mathcal C$ with its given
grading. Multiplicativity on direct sums gives the assertion for
arbitrary objects.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:q55-braid}
Let $\mathcal C$ be a braided integral fusion category over
$\mathbb C$ of odd dimension with positive spherical structure.
All determinants $\delta_{\mathcal C}(X,Y)$
are one. In particular the diagonal identity~\eqref{eq:me-det-rule} holds.
\end{proposition}
\begin{proof}
Denote by $\mathcal C^{\mathrm{op}\otimes}$ the category with
reversed tensor product. The identity functor from $\mathcal C$
to $\mathcal C^{\mathrm{op}\otimes}$ has tensorator
$c^{\mathcal C}_{V,U}:V\otimes U\to U\otimes V$ at $(U,V)$.
The hexagons give a monoidal equivalence, hence a braided
equivalence of the corresponding centers.

Let $\mathcal Z_r(\mathcal C)$ denote the right center, whose
objects have half-braidings $t^Z_U:U\otimes Z\to Z\otimes U$,
and let $\beta_{Z,W}=t^W_Z$ be its braiding. By definition
$\mathcal Z(\mathcal C^{\mathrm{op}\otimes})$ is the right center
with reversed tensor product and crossing $\beta_{W,Z}$ at $(Z,W)$.
The identity functor from this category to $\mathcal Z_r(\mathcal C)$
has tensorator $\beta_{Z,W}:Z\otimes W\to W\otimes Z$.
The hexagons for $\beta$ give coherence and both composites in
the braided functor diagram are $\beta_{W,Z}\beta_{Z,W}$.

Finally, inverting the right half-braidings identifies the right
center with $\mathcal Z(\mathcal C)$ endowed with the reverse
braiding $c_{W,Z}^{-1}$, by \cite[Rem.~2.2, pp.~40--41]{NS}.
The composite preserves underlying objects up to isomorphism.
It preserves the positive spherical structures by uniqueness,
and the twist for the reverse braiding is the inverse twist.
Thus the central simples are permuted with the multiplicities
in~\eqref{eq:me-moments} unchanged and their twists inverted.
It follows that $\delta_{\mathcal C}(X,Y)$ is its own inverse.
All twists have odd order by \cite[Thms.~5.5 and 8.4]{NS},
so $\delta_{\mathcal C}(X,Y)=1$.
\end{proof}

\section{The two categorical exponents}\label{sec:me-mono}

\begin{proof}[Proof of Theorem~\ref{thm:me-sign}]
Fix the spherical structure on $\mathcal C$. For objects $Z,W$
of $\mathcal Z(\mathcal C)$, the balancing identity gives
\begin{equation}\label{eq:me-bal}
 \theta_{Z\otimes W}=(\theta_Z\otimes\theta_W)c_{W,Z}c_{Z,W}.
\end{equation}
The two factors on the right commute by naturality. It follows
from~\eqref{eq:me-etingof} that $\theta^r$ is monoidal if and
only if $\operatorname{qexp}(\mathcal C)$ divides $r$.
By \cite[Prop.~6.1, pp.~53--54]{NS} each monoidal power of the
twist has order at most two. We shall recover this power from
the indicators of the simple objects of $\mathcal C$.

Recall that the spherical dimension of a simple object $X$ is
real and nonzero. Indeed, the coevaluation and the right evaluation
pair nontrivially since the unit has multiplicity one in
$X\otimes X^*$. By rigidity, the matrices of left multiplication
by $[X]$ and $[X^*]$ in the simple basis are transposes of one
another. Their sum has the eigenvalue
$\dim(X)+\dim(X^*)=2\dim(X)$, since the dimension is a character
of the Grothendieck algebra. This sum is real symmetric.
The same argument applies to the simple objects of the center.

We first show that the twist of $I_{\mathcal C}(\mathbf1)$ is
trivial without any positivity assumption. For a central object
$Z$ and $f:F_{\mathcal C}Z\to\mathbf1$, naturality of the
half-braiding in its second variable gives
$(f\otimes\operatorname{id}_Z)c_{Z,Z}=\operatorname{id}_Z\otimes f$,
where we suppress the forgetful functor. Postcomposing the
curl~\eqref{eq:me-curl} by $f$ gives
\begin{equation}\label{eq:me-curl-unit}
 f F_{\mathcal C}(\theta_Z)=
 \widetilde{\operatorname{ev}}_Z
 (\operatorname{id}_Z\otimes f\otimes\operatorname{id}_{Z^*})
 (\operatorname{id}_Z\otimes\operatorname{coev}_Z)=f .
\end{equation}
Indeed $(f\otimes\operatorname{id}_{Z^*})\operatorname{coev}_Z=f^*$
and $\widetilde{\operatorname{ev}}_Z(\operatorname{id}_Z\otimes f^*)
=f^{**}j_Z=f$. Taking $Z=I_{\mathcal C}(\mathbf1)$ and $f$ the
counit, we see that $\theta_Z$ and $\operatorname{id}_Z$ have the
same image under adjunction.

Suppose that $r=\operatorname{qexp}(\mathcal C)$. By~\eqref{eq:me-bal}
the power $\theta^r$ is monoidal. Since $\theta_{Z^*}=\theta_Z$
as scalars and $Z\otimes Z^*$ contains the unit, $\theta_Z^r$
is a sign for every simple central object $Z$. Let $Z,W$ be two
such objects. If $F_{\mathcal C}Z$
and $F_{\mathcal C}W$ have a common simple constituent $X$, then
$F_{\mathcal C}(Z\otimes W^*)$ contains $\mathbf1$. Some simple
summand of $Z\otimes W^*$ is therefore a summand of
$I_{\mathcal C}(\mathbf1)$. By~\eqref{eq:me-curl-unit} its twist
is trivial. Thus $\theta_Z^r\theta_W^r=1$, and the two signs agree.

Every simple $X$ occurs in the image of a central simple. Indeed,
the decomposition in~\eqref{eq:me-projiso} holds for any fusion
category by \cite[Prop.~9.2.2 and Rem.~9.2.3]{EGNO}, and the term
indexed by $\mathbf1$ is $X$.
It follows that $\theta^r$ acts on $I_{\mathcal C}(X)$ by a
single sign. By \cite[Prop.~4.5, Eq.~(4.4)]{NS}, we have
$\dim(I_{\mathcal C}(X))=\dim(\mathcal C)\dim(X)$.
The indicator formula~\eqref{eq:me-ns} identifies this sign
with $\lambda_X$, proving~\eqref{eq:me-sign}. Choose central
simples lying over $X$ and $X'$ in this sense. Every simple
constituent of $X\otimes X'$ occurs in the image of some simple
summand of their product. Monoidality now gives~\eqref{eq:me-fusion}.

Conversely, let $r>0$ satisfy~\eqref{eq:me-fusion}. The signs
define a monoidal natural automorphism $\eta$ of the identity
functor on $\mathcal C$, acting by $\lambda_X$ on each simple
$X$. For every central object $Z$, the morphism
$\eta_{F_{\mathcal C}Z}$ is central. Indeed, naturality of $\eta$
at $c_{Z,U}$ gives
\begin{equation}\label{eq:me-eta-center}
 c_{Z,U}(\eta_{F_{\mathcal C}Z}\otimes\eta_U)
   =(\eta_U\otimes\eta_{F_{\mathcal C}Z})c_{Z,U}.
\end{equation}
By naturality of the half-braiding in $U$, we can cancel $\eta_U$
in~\eqref{eq:me-eta-center}. If $Z$ is simple in the center,
Schur's lemma therefore gives a sign $\epsilon_Z$ such that
$\eta_{F_{\mathcal C}Z}=\epsilon_Z\operatorname{id}_{F_{\mathcal C}Z}$.
In particular $\lambda_X=\epsilon_Z$ whenever $b_X^{\mathcal C}(Z)>0$.

We now use a signed version of the argument in the proof of
\cite[Thm.~5.5, Eqs.~(5.1)--(5.2), p.~49]{NS}. Multiplying the
indicator formula~\eqref{eq:me-ns} by $\lambda_X\dim(X)$ and
summing over the simple objects of $\mathcal C$, we obtain
\begin{equation}\label{eq:me-signed-sum}
\begin{aligned}
 \dim(\mathcal C)^2
 &=\dim(\mathcal C)\sum_X\lambda_X\dim(X)\nu_r(X)\\
 &=\sum_Z\theta_Z^r\dim(Z)
          \sum_X b_X^{\mathcal C}(Z)\lambda_X\dim(X)\\
 &=\sum_Z\epsilon_Z\theta_Z^r\dim(Z)^2 .
\end{aligned}
\end{equation}
Here $Z$ runs over the simple objects of the center. Moreover,
$\sum_Z\dim(Z)^2=\dim(\mathcal C)^2$, as follows also by summing
$\dim(I_{\mathcal C}(X))=\dim(\mathcal C)\dim(X)$ with weights
$\dim(X)$. Each $\dim(Z)^2$ is strictly positive and each
$\epsilon_Z\theta_Z^r$ has absolute value one. Taking real parts
in~\eqref{eq:me-signed-sum} gives $\theta_Z^r=\epsilon_Z$ for
every simple central object $Z$.

Consequently $F_{\mathcal C}(\theta_Z^r)=\eta_{F_{\mathcal C}Z}$
for all central objects $Z$. Since $F_{\mathcal C}$ is a faithful
tensor functor, $\theta^r$ is monoidal. Thus
$\operatorname{qexp}(\mathcal C)$ divides $r$.

At the least such $r$, the order of the twist is a multiple of
$r$ dividing $2r$. It equals $r$ precisely when all signs are
positive. This proves the assertion on the Frobenius--Schur
exponent by~\eqref{eq:me-ns}. If a negative sign occurs, the two
full additive subcategories spanned by the simples of each sign
give a faithful grading by~\eqref{eq:me-fusion}, since
$\lambda_{\mathbf1}=1$. Finally, on a simple object a change of
spherical structure multiplies the indicator and the dimension
by the same scalar \cite[Rem.~5.2, p.~47]{NS}. Hence the signs
and the grading are independent of this choice.
\end{proof}

\begin{remark}\label{rem:me-sign-period}
For a complex spherical fusion category $\mathcal C$, let
$r=\operatorname{qexp}(\mathcal C)$. The proof of
Theorem~\ref{thm:me-sign} and~\eqref{eq:me-ns} give
$\nu_{n+r}(X)=\lambda_X\nu_n(X)$ for every simple $X$ and $n\geq1$.
If $\lambda_X=-1$, the indicators of $X$ sum to zero over a full
period of length $2r$. Moreover $\nu_r(X)\ne0$, so $\mathbf1$
occurs in $X^{\otimes r}$. By~\eqref{eq:me-fusion} we have
$(-1)^r=1$. In particular, when the two exponents differ, the
Frobenius--Schur exponent is divisible by four.
\end{remark}

\begin{example}\label{ex:me-sign-compatibility}
The multiplicativity in~\eqref{eq:me-fusion} is essential.
Let $G=\mathbb F_2^2$ and consider $\operatorname{Vec}_G^\omega$
over $\mathbb C$ with the positive spherical structure and
$\omega(a,b,c)=(-1)^{a_1b_2c_2}$. Trilinearity gives a normalized
$3$-cocycle. By the cyclic indicator calculation preceding
\cite[Lem.~9.3(i), pp.~68--69]{NS},
$\nu_2(\delta_a)=\omega(a,a,a)=(-1)^{a_1a_2}$.
Both standard generators have sign one and their sum has sign
minus one. Thus $r=2$ gives signs but fails~\eqref{eq:me-fusion}.
The Frobenius--Schur exponent is four by
\cite[Thm.~9.2]{NS}, since the restriction to the subgroup
generated by $(1,1)$ has order two. Theorem~\ref{thm:me-sign}
then gives $\operatorname{qexp}(\operatorname{Vec}_G^\omega)=4$.
\end{example}

\section{Pointed fusion categories}\label{sec:q55-minimum}

A fusion category is pointed if all its simple objects are invertible.
Such categories over $\mathbb C$ are classified by a finite group
$G$ and an associator class in $H^3(G,\mathbb C^\times)$, up to
transport by group isomorphisms \cite[Prop.~2.6.1(iii) and Rem.~2.6.2]{EGNO}.
A normalized $3$-cocycle on $G$ is a
function $\omega:G^3\to\mathbb C^\times$ taking value one when
one of its arguments is the identity and satisfying
\begin{equation}\label{eq:q55-cocycle}
 \omega(y,z,t)\omega(x,yz,t)\omega(x,y,z)=
 \omega(xy,z,t)\omega(x,y,zt).
\end{equation}
We use $\omega$ as the scalar of the associator from the left to
the right parenthesization. Put
\begin{equation}\label{eq:q55-pi}
 \pi_\omega(g)=\prod_{j=0}^{o(g)-1}\omega(g,g^j,g).
\end{equation}
This product is unchanged by a coboundary, since its factors
telescope. We write $C_m=\mathbb Z/m\mathbb Z$ additively and use
least nonnegative representatives. Put $\zeta_m=\exp(2\pi i/m)$.
By \cite[Ex.~2.6.4, Eq.~(2.34)]{EGNO} the cocycle
\begin{equation}\label{eq:me-cocycle}
 \alpha_m(a,b,c)=\zeta_m^{a\lfloor(b+c)/m\rfloor}
\end{equation}
generates $H^3(C_m,\mathbb C^\times)$. Its value in~\eqref{eq:q55-pi}
at the additive generator is $\zeta_m$. Thus the order of
$\pi_\omega(g)$ is $r_\omega(g)$ and divides $o(g)$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:q55-pointed}
Let $G$ be a finite group, let $\omega$ be a normalized complex
$3$-cocycle on $G$ and let $\mathcal C=\operatorname{Vec}_G^\omega$
with its positive spherical structure. For $g,h\in G$ one has
\begin{equation}\label{eq:q55-class}
 \det(1-z\mathsf T_{\delta_g,\delta_h})=
 \begin{cases}
 (1-\pi_\omega(g)z^{o(g)})^{|C_G(g)|/o(g)},&
             h\in\operatorname{Cl}_G(g),\\
 1,&h\notin\operatorname{Cl}_G(g).
 \end{cases}
\end{equation}
In particular $\operatorname{FSexp}(\delta_g)=o(g)r_\omega(g)$.
\end{proposition}
\begin{proof}
First work in the cyclic subcategory generated by $\delta_g$.
Identify $g$ with $1\in C_m$ for $m=o(g)$. We may take the
associator to be $\alpha_m^k$ where $\zeta_m^k=\pi_\omega(g)$.
For $m=1$ the assertion is immediate. A half-braiding on $\delta_a$
is given by scalars $\gamma(b)$ on $\delta_b$. Inserting the
associator in~\eqref{eq:me-half} gives
\begin{equation}\label{eq:me-carry}
 \gamma(b)\gamma(c)=
   \zeta_m^{ka\lfloor(b+c)/m\rfloor}\gamma([b+c]_m).
\end{equation}
Indeed, the factors $\alpha_m(b,a,c)^k$ and
$\alpha_m(b,c,a)^k$ cancel. The solutions are
$\gamma(b)=q^b$ with $q^m=\zeta_m^{ka}$. The resulting $m^2$
central lines exhaust the center by its dimension. Their twists
are $q^a$ by the curl formula~\eqref{eq:me-curl}. For $a=1$
the twists are therefore all roots of $t^m-\pi_\omega(g)$, each
with multiplicity one. The polynomial in the cyclic subcategory
is $1-\pi_\omega(g)z^m$.
Apply Corollary~\ref{cor:me-generated} to the grading by $G$.
The index of $\langle g\rangle$ in $C_G(g)$ gives precisely the
exponent in~\eqref{eq:q55-class}. Finally the least common order
of the roots of $t^m-\pi_\omega(g)$ is $m r_\omega(g)$, since their
ratios exhaust the $m$th roots of unity. Apply~\eqref{eq:me-row}.
\end{proof}

The formula for $\operatorname{FSexp}(\delta_g)$ is also given
in the discussion preceding \cite[Thm.~9.2, p.~67]{NS}.
To compare Theorem~\ref{thm:me-sign} with Natale's criterion, put
$m=o(g)$. Multiplying~\eqref{eq:q55-class} over $h\in G$ gives
$P^{\mathcal C}_{\delta_g}(z)=(1-\pi_\omega(g)z^m)^{|G|/m}$.
Taking the formal logarithm and using~\eqref{eq:me-regular-poly}
shows that $\nu_n(\delta_g)=0$ if $m\nmid n$, and
$\nu_n(\delta_g)=\pi_\omega(g)^{n/m}$ otherwise.
Compare the cyclic calculation preceding
\cite[Lem.~9.3(i), pp.~68--69]{NS}.

Thus a candidate $n$ in~\eqref{eq:me-fusion} must satisfy $g^n=1$
for all $g\in G$. For such $n$, the function
$g\mapsto\nu_n(\delta_g)$ is precisely $\pi_{n,\omega}$ of
\cite[Eqs.~(5.1)--(5.2), p.~264]{Nat07}. Inversion on $\langle g\rangle$
acts trivially on its third cohomology, since it acts by the
square of $-1$ \cite[Ex.~2.6.4]{EGNO}. It follows that
$\pi_\omega(g^{-1})=\pi_\omega(g)$. Hence if $\pi_{n,\omega}$
is a one-dimensional character, it takes values in $\{1,-1\}$.
Consequently~\eqref{eq:me-fusion} in the pointed case is exactly
the character condition of Natale
\cite[Lem.~5.1 and Prop.~5.6(ii), pp.~263--264]{Nat07}.

\subsection{Proof of the equivalences in Theorem~\ref{thm:me-class-intro}}
Suppose now that $|G|$ is odd. The signed leading coefficients
in~\eqref{eq:q55-class} give
\begin{equation}\label{eq:q55-reg}
 \delta_{\mathcal C}(\delta_g,\delta_g)
   =\pi_\omega(g)^{|C_G(g)|/o(g)},\qquad
 \Delta_{\mathcal C}(\delta_g)
   =\pi_\omega(g)^{|G|/o(g)}.
\end{equation}
The second equality proves the first assertion of Theorem~\ref{thm:me-class-intro}. In the grading by
$G$ each component has a single simple object. Part~\ref{it:me-diag}
of Theorem~\ref{thm:me-square-intro} thus forces each individual
determinant in the row of $\delta_g$ to be one. By
\eqref{eq:q55-class} and~\eqref{eq:q55-reg} this happens precisely
when $o(g)r_\omega(g)$ divides $|C_G(g)|$. Conversely triviality
of every determinant in the row implies~\eqref{eq:me-det-rule}
by additivity of the multiplicities.\hfill$\square$

Consequently all the regular determinants are one precisely when
$\operatorname{FSexp}(\mathcal C)$ divides $|G|$, by
\cite[Thm.~9.2, p.~67]{NS}. For odd $|G|$ this is the global
divisibility criterion of \cite[Prop.~5.10 and Thm.~5.12, pp.~266--267]{Nat07},
since the two categorical exponents then coincide.
Passing from the regular determinant to the diagonal identity
replaces $|G|$ by $|C_G(g)|$ in the test for each $g$.
If $\gcd(o(g),|\operatorname{Cl}_G(g)|)=1$ for every $g$,
the two tests are equivalent, since $r_\omega(g)$ divides $o(g)$.
This applies to abelian groups and to groups of square-free order.

For comparison, if $|G|$ is even, let $s_g$ be the common
determinant in~\eqref{eq:q55-class} for $h\in\operatorname{Cl}_G(g)$.
For $X=\delta_g$ the identity~\eqref{eq:me-det-rule} holds for
all simple $Y$ precisely when $s_g=1$ if $g$ is a square in $G$,
and $s_g^2=1$ otherwise. Indeed, if $h^2$ is conjugate to $g$,
the equation reads $s_g=1$ or $s_g=s_g^2$. If $g$ is not a square,
the left hand side is always one. For the generator $g$ of $C_2$
with trivial cocycle, $s_g=-1$ and the identity holds.

\Needspace{5\baselineskip}
\begin{example}\label{prop:me-cycle}
For $\mathcal C=\operatorname{Vec}_{C_m}^{\alpha_m}$,
Proposition~\ref{prop:q55-pointed} gives the characteristic
polynomial $t^m-\zeta_m$ at $(\delta_1,\delta_1)$. The double
braiding between the central lines $(a,q)$ and $(b,u)$ of
\eqref{eq:me-carry} is $q^bu^a$. Its $m$th power is $\zeta_m^{2ab}$.
Taking $(a,q)=(b,u)=(1,\zeta_{m^2})$ attains the resulting bound.
Thus
\begin{equation}\label{eq:me-cyclic-orders}
 \operatorname{FSexp}(\mathcal C)=m^2,\qquad
 \operatorname{qexp}(\mathcal C)=m^2/\gcd(2,m).
\end{equation}
For the first equality see also \cite[Lem.~9.3(i)]{NS}.
When $m$ is odd, the second equality follows also from
\cite[Ex.~5.8, Eq.~(5.3), and Lem.~5.9, pp.~265--266]{Nat07}.
Indeed, for $\zeta=\zeta_m$ Natale's cocycle and $\alpha_m$
in~\eqref{eq:me-cocycle} agree on all triples $(1,j,1)$.
Thus both give $\zeta_m$ in~\eqref{eq:q55-pi} at the generator
and represent the same cohomology class.
For $m>1$ odd both exponents violate the analogue of
\cite[Thm.~1.1]{KOS}. For even $m$ the Frobenius--Schur exponent
violates the analogue of \cite[Cor.~8.2]{KOS}.
\end{example}

\subsection{Trivial cyclic restrictions and fiber functors}
\Needspace{5\baselineskip}
\begin{example}\label{ex:me-alt}
Let $p$ be an odd prime, $G=\mathbb F_p^3$ and
$\omega(a,b,c)=\zeta_p^{a_1b_2c_3}$. Trilinearity gives
\eqref{eq:q55-cocycle}. Since $\sum_{j=0}^{p-1}j$ is divisible
by $p$, $\pi_\omega(g)=1$ for every $g$. Thus all the determinants
in Corollary~\ref{cor:me-det} are one. Nevertheless
$\operatorname{Vec}_G^\omega$ has no fiber functor. Indeed, the
tensor structure of such a functor on the graded lines would
trivialize $\omega$. For an abelian group the product
\begin{equation}\label{eq:me-alt}
 \prod_{\sigma\in S_3}
 \omega(e_{\sigma(1)},e_{\sigma(2)},e_{\sigma(3)})^{
                 \operatorname{sgn}(\sigma)}
\end{equation}
equals one for every coboundary, by pairwise cancellation of the
values of the $2$-cochain. For the standard basis of $\mathbb F_p^3$
the product in~\eqref{eq:me-alt} equals $\zeta_p$.
\end{example}

\subsection{The least dimension in Theorem~\ref{thm:me-class-intro}}
Let $p$ be an odd prime. Write
\begin{equation}\label{eq:q55-pgroup}
 G_p=C_{p^2}\rtimes_{1+p}C_p,\qquad
 (a,i)(b,j)=(a+(1+p)^i b,i+j),
\end{equation}
where the first coordinate is taken modulo $p^2$ and the second
modulo $p$. Put $x=(1,0)$ and $K=\langle x^p\rangle$.
For $a\in C_{p^2}$ put $u_t(a)=[(1+p)^t a]_{p^2}$. Consider the
following product of the cyclic cocycles in~\eqref{eq:me-cocycle},
\begin{equation}\label{eq:q55-norm}
 \omega\big((a,i),(b,j),(c,k)\big)=
 \prod_{t=0}^{p-1}
 \alpha_{p^2}\big(u_t(a),u_{t+i}(b),u_{t+i+j}(c)\big).
\end{equation}

\begin{lemma}\label{lem:q55-carry}
For every odd prime $p$, the function~\eqref{eq:q55-norm} is a
normalized complex $3$-cocycle on $G_p$. Its restriction to $K$ is
trivial, $\pi_\omega(x)=\zeta_p$, and $r_\omega(g)$ divides $p$
for every $g\in G_p$.
\end{lemma}
\begin{proof}
For each $t$ apply~\eqref{eq:q55-cocycle} to $\alpha_{p^2}$ and
the four entries $u_t(a)$, $u_{t+i}(b)$, $u_{t+i+j}(c)$ and
$u_{t+i+j+k}(d)$.
Addition of adjacent entries modulo $p^2$ corresponds to
multiplication in~\eqref{eq:q55-pgroup}. Multiply the identities
over $t$ and replace $t$ by $t+i$ in the product omitting the
first entry. This proves~\eqref{eq:q55-cocycle}, and normalization
is immediate.

On $K$ all $p$ factors in~\eqref{eq:q55-norm} are equal and are
$p$th roots of unity, so the restriction is trivial.
On $\langle x\rangle$ the $t$th factor is the pullback of
$\alpha_{p^2}$ by multiplication by $(1+p)^t$. This automorphism
acts on $H^3(C_{p^2},\mathbb C^\times)$ by multiplication by
$(1+p)^{2t}$ by \cite[Ex.~2.6.4]{EGNO}. Hence
\begin{equation}\label{eq:q55-carries}
 \pi_\omega(x)=\zeta_{p^2}^{\,\sum_{t=0}^{p-1}(1+p)^{2t}}
               =\zeta_{p^2}^{\,p}=\zeta_p .
\end{equation}
For $g=(a,i)$ one has $g^p=(pa,0)$, since
$\sum_{j=0}^{p-1}(1+p)^{ij}\equiv p\bmod p^2$.
If $o(g)=p^2$, its subgroup of order $p$ is therefore $K$.
Under the parametrization~\eqref{eq:me-cocycle}, restriction
from $C_{p^2}$ to its subgroup of order $p$ reduces the parameter
modulo $p$. Indeed, substitute $pa,pb,pc$ for the three arguments
of $\alpha_{p^2}$. Thus the class on $\langle g\rangle$ has order
dividing $p$. This is automatic for $o(g)\leq p$.
\end{proof}

We record a reduction which will also be used in
Section~\ref{sec:q55-split}.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:me-two-primes}
Let $\mathcal C$ be a nonpointed integral fusion category over
$\mathbb C$ whose dimension is a product of two distinct odd primes.
Then $\mathcal C$ admits a braiding and the primes can be ordered
as $s,r$ with $s\mid r-1$.
\end{lemma}
\begin{proof}
The prime cyclic step in the proof of \cite[Thm.~9.15.9, pp.~319--320]{EGNO} gives
either an extension by a cyclic group of prime order $s$ or an
equivariantization by such a group. The smaller category is
$\operatorname{Vec}_{C_r}^{\eta}$ for the other prime $r$
by \cite[Cor.~9.14.5]{EGNO}.

In an extension every homogeneous component has dimension $r$
by \cite[Thm.~3.5.2]{EGNO}. The $r$ neutral invertibles act
transitively on its simples, since for two such simples $U,V$ the
object $V\otimes U^*$ has an invertible constituent taking $U$ to
$V$. The orbit size is one or $r$. Size one gives a simple of
dimension $\sqrt r$, excluded by integrality. Size $r$ gives only
invertibles. Thus the extension case is impossible.

In an equivariantization the action on $C_r$ must be nontrivial.
Otherwise every stabilizer is $C_s$, with one-dimensional irreducible
projective representations, so every equivariant simple is invertible
by \cite[Rem.~4.15.8 and Prop.~4.15.9]{EGNO}. A generator thus acts
by a unit $u$ of order $s$ modulo $r$. In particular $s\mid r-1$.
The tensor action fixes
$[\eta]\in H^3(C_r,\mathbb C^\times)$, where this unit acts by its
square \cite[Prop.~2.6.1, Rem.~2.6.2 and Ex.~2.6.4]{EGNO}. As $s$ is odd,
$u^2\ne1$ modulo $r$. Consequently $[\eta]=0$.
After trivializing $\eta$, every tensor autoequivalence of
$\operatorname{Vec}_{C_r}$ preserves its usual symmetric braiding.
Indeed the tensorator, in the graded line basis, is a $2$-cocycle
on $C_r$. Every such cocycle is a coboundary, since one can
normalize a lift of the generator to have $r$th power one.
In particular the tensorator is symmetric. The ordinary symmetry
is therefore equivariant and induces a braiding on the
equivariantization.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:me-class-intro}]
The orders of the elements in~\eqref{eq:q55-pgroup} divide $p^2$.
Lemma~\ref{lem:q55-carry} and~\eqref{eq:q55-reg} show that all
regular determinants are one. Since
$C_{G_p}(x)=\langle x\rangle$ and $\operatorname{Cl}_{G_p}(x)=xK$,
one has
\begin{equation}\label{eq:q55-counter}
 \delta_{\mathcal C}(\delta_x,\delta_x)=\zeta_p,\qquad
 \delta_{\mathcal C}(\delta_x,\delta_{x^2})=1
 \qquad(\mathcal C=\operatorname{Vec}_{G_p}^{\omega}).
\end{equation}
Here $x^2K\ne xK$. These equalities contradict the diagonal
identity~\eqref{eq:me-det-rule}. For $p=3$ the three nontrivial
entries in the row correspond to $x,x^4,x^7$. All three equal
$\zeta_3$, so their product is one.

An odd dimension below $27$ is one, a prime, a prime square or a
product of two distinct odd primes. Dimensions one and prime give
pointed categories, as do odd prime squares
\cite[Cor.~9.14.5 and Prop.~9.14.9]{EGNO}. The underlying groups in
these cases are abelian. The coprimality criterion following~\eqref{eq:q55-reg} settles
these cases and all pointed categories of square-free dimension.

The nonpointed case of a product of two distinct odd primes
follows from Lemma~\ref{lem:me-two-primes} and
Proposition~\ref{prop:q55-braid}.
\end{proof}

\section{Cube-free order and the nonpointed minimum}\label{sec:q55-split}

For a subgroup $P$ of $G$, $C_G(P)$ denotes its elementwise
centralizer. The distinction between $C_G(P)$ and $C_G(x)$ for
$x\in P$ determines when the two divisibilities in
Theorem~\ref{thm:me-class-intro} differ in cube-free order.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:me-cubefree}
Let $G$ have odd cube-free order and let $\omega$ be a normalized
complex $3$-cocycle with
$\operatorname{FSexp}(\operatorname{Vec}_G^\omega)\mid |G|$.
The diagonal identity~\eqref{eq:me-det-rule} holds for all simple
pairs in $\operatorname{Vec}_G^\omega$ if and only if for every
noncyclic Sylow subgroup $P$ of $G$ and every $x\in P$ one has
\begin{equation}\label{eq:me-centcrit}
 \pi_\omega(x)\ne1\ \Longrightarrow\ C_G(x)=C_G(P).
\end{equation}
\end{theorem}
\begin{proof}
For $g\in G$ let $g_p$ be its $p$-part. The $p$-part of
$r_\omega(g)$ equals $r_\omega(g_p)$. Indeed, if $o(g)=m$ and
$p^a$ is the $p$-part of $m$, restriction from $C_m$ to its
subgroup of order $p^a$ sends the class of $\alpha_m$ to that of
$\alpha_{p^a}$, by inserting the multiples of $m/p^a$
in~\eqref{eq:me-cocycle}. Changing the generator does not affect
the order. In particular, if a Sylow $p$-subgroup is cyclic, the
global divisibility applied to its generator forces the restriction
to that subgroup to be trivial. There is then no additional
$p$-divisibility to check in $|C_G(g)|$, since $\langle g\rangle$
is contained in $C_G(g)$.

Each noncyclic Sylow $p$-subgroup $P$ is elementary abelian of
order $p^2$. If $x=g_p\in P$ and $\pi_\omega(x)\ne1$, the required
$p$-part of the local divisibility is $p^2\mid |C_G(g)|$. Under
\eqref{eq:me-centcrit} the element $g$ centralizes $P$, proving
sufficiency.

Conversely, fix $P,x$ as in~\eqref{eq:me-centcrit} with
$\pi_\omega(x)\ne1$ and put $L=C_G(x)$. For every $p'$-element
$y$ of $L$, the $p$-part of $xy$ is $x$. Moreover
$C_G(xy)=C_L(y)$ since $x,y$ are powers of $xy$. The local
divisibility for $xy$ implies that $C_L(y)$ contains a Sylow
$p$-subgroup of $L$. For $t\in L$ apply this observation to its
$p'$-part $y$. Choose a Sylow $p$-subgroup of $C_L(y)$ containing
$t_p$. It has order $p^2$ and is abelian, so $t$ centralizes it.
Thus $L$ is the union of the $L$-conjugates of $C_L(P)$.
A proper subgroup cannot have this property. Indeed the number of
its conjugates is at most its index and they all contain the
identity. Hence $L=C_L(P)=C_G(P)$.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}\label{prop:q55-split}
Let $p,q$ be odd primes with $q\mid p-1$. Consider the nonabelian
group $F=C_p\rtimes C_q$ and let $G=C_p\times F$. Inflate
$\alpha_p$ from the first factor to $G$. On the first factor
the Frobenius--Schur exponent is $p^2$, and on
$\operatorname{Vec}_F$ it is $pq$. Their Deligne product has
Frobenius--Schur exponent $p^2q$, since the rotation~\eqref{eq:me-rotate-fs}
factors and the Frobenius--Schur exponent of each factor divides
that of the product.
Equivalently one can apply \cite[Thm.~9.2, p.~67]{NS}.
All regular determinants are therefore one.
For $x=(1,1_F)$ we have $\pi_\omega(x)=\zeta_p$ and $C_G(x)=G$,
whereas the Sylow $p$-subgroup is not central. Theorem~\ref{thm:me-cubefree}
gives a failure of~\eqref{eq:me-det-rule}. Explicitly, if $b$ generates
the complement $C_q$, the element $(1,b)$ has order $pq$,
centralizer of order $pq$ and cyclic restriction of order $p$.
\end{example}

\Needspace{5\baselineskip}
\begin{example}\label{ex:me-nonpointed}
For the same primes and group $F$ as in
Example~\ref{prop:q55-split}, consider
$\mathcal C=\mathcal A\boxtimes\operatorname{Rep}(F)$, where
$\mathcal A=\operatorname{Vec}_{C_p}^{\alpha_p}$.
All component determinants of every faithful group grading of
$\mathcal C$ are one. Indeed its Grothendieck ring is commutative,
so any faithful grading group is abelian. To see the latter, compare
the degrees of the nonzero products in the two orders. By
Theorem~\ref{thm:me-component} it suffices to check the regular
determinants.

The center of a Deligne product is the product of the centers,
as is seen by restricting the half-braidings to the factors.
The induction functors and the operators in~\eqref{eq:me-space}
therefore factor. For a simple $U$ of $\operatorname{Rep}(F)$ the
determinant of a tensor product and Proposition~\ref{prop:q55-braid}
give
\begin{equation}\label{eq:me-nonpointed}
 \Delta_{\mathcal C}(\delta_a\boxtimes U)
   =\Delta_{\mathcal A}(\delta_a)^{|F|d_U}=1 .
\end{equation}
Here the exponent $|F|d_U$ is the dimension of the induced object
in the second factor, and $p$ divides $|F|$.
Let $X=\delta_1\boxtimes\mathbf1$, where $1$ in the subscript
denotes the additive generator. The multiplicity of the unit in
$F_{\operatorname{Rep}(F)}I_{\operatorname{Rep}(F)}(\mathbf1)$
is the rank of $\operatorname{Rep}(F)$, since
$F_{\operatorname{Rep}(F)}I_{\operatorname{Rep}(F)}(\mathbf1)$
is the direct sum of $U\otimes U^*$ over the simple objects $U$
by \cite[Prop.~9.2.2, Rem.~9.2.3 and Eq.~(9.5)]{EGNO}. Each of these summands
contains the unit once. The group $F$ has
$q+(p-1)/q$ classes, by counting the orbits in the normal subgroup
and the $q-1$ remaining cosets. Consequently
\begin{equation}\label{eq:me-nonpt-pair}
 \delta_{\mathcal C}(X,X)=\zeta_p^{\,q+(p-1)/q},\qquad
 \delta_{\mathcal C}(X,X^{\otimes2})=1 .
\end{equation}
Multiplying the exponent of $\zeta_p$ by $q$ gives $q^2-1$
modulo $p$, which is nonzero since $1<q<p-1$.
Thus~\eqref{eq:me-det-rule} fails. For $p=7$ and $q=3$ the
dimension is $147$ and the first determinant in~\eqref{eq:me-nonpt-pair}
is $\zeta_7^5$.
\end{example}

\subsection{Cyclic gradings with one simple object in each nonzero degree}

We first compute the determinants needed for the lower bound.
The same argument will handle the two dimensions $27$ and $45$.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:me-neutral-rows}
Let $\mathcal C$ be a complex integral fusion category of odd
dimension with its positive spherical structure. Suppose that
$\mathcal C$ has a faithful $C_s$-grading, $s>1$, such that the
neutral component $\mathcal D$ is pointed with abelian group of
invertibles $K$, and each component of degree $j\ne0$ has just
one simple object $X_j$ up to isomorphism. Then the restriction of
$\delta_{\mathcal C}$ to $K\times K$ is a bicharacter. Moreover,
the diagonal identity~\eqref{eq:me-det-rule} holds for all simple
$X,Y$ if and only if $\Delta_{\mathcal C}(X)=1$ for every simple $X$.
\end{lemma}
\begin{proof}
We identify elements of $K$ with the corresponding simple objects
of $\mathcal D$. The action of $\mathcal D$ by left tensor product
on a component of nonzero degree gives a tensor functor
$\mathcal D\to\operatorname{End}_{\mathbb C}(\operatorname{Vec})$,
since the component is equivalent to $\operatorname{Vec}$ as a
linear category. Evaluation at the ground field identifies this
category of linear endofunctors, with composition, with
$\operatorname{Vec}$. The functor sends the elements of $K$ to
lines, so its tensorators trivialize the associator of $\mathcal D$.
Thus $\mathcal D\simeq\operatorname{Vec}_K$ as a tensor category.

Write $\widehat K=\operatorname{Hom}(K,\mathbb C^\times)$.
A central simple over $u\in K$ is given by a character $\chi$
specifying its half-braiding. These $|K|^2$ lines exhaust the
center of $\mathcal D$. Their group $A$, the forgetful map $f$
and the twist $Q$ are given by
\begin{equation}\label{eq:me-neutral-metric}
 A=K\times\widehat K,\qquad f(u,\chi)=u,\qquad Q(u,\chi)=\chi(u).
\end{equation}

The full subcategory of $\mathcal Z(\mathcal C)$ consisting of
objects whose forgetful images belong to $\mathcal D$ is equivalent
to $\mathcal Z(\mathcal D)^{C_s}$ by
\cite[Eq.~(18), Rem.~3.4 and Thm.~3.5, Eq.~(30)]{GNN}.
Indeed, the equivalence in that theorem preserves the underlying object of
$\mathcal C$, and the neutral component of the relative center
is $\mathcal Z(\mathcal D)$. To pass to the convention of
\eqref{eq:me-half}, one inverts the half-braidings on both sides
as in \cite[Rem.~2.2]{NS}. Write $T_j$ for the resulting action
on $\mathcal Z(\mathcal D)$ and also for the induced automorphism
of $A$. Each $T_j$ preserves $Q$, since it is braided and
preserves the positive spherical structure.

For $U\in K$, the object $I_{\mathcal C}(U)$ belongs to this
subcategory by~\eqref{eq:me-projiso}. On the subcategory the
forgetful functor to $\mathcal D$ factors as $F_{\mathcal D}R$,
where $R$ forgets the equivariant structure. Since the subcategory
is full, $I_{\mathcal C}(U)$ still represents
$\operatorname{Hom}_{\mathcal D}(F_{\mathcal D}R(-),U)$ there.
Composing right adjoints therefore gives
\begin{equation}\label{eq:me-neutral-induction}
 R I_{\mathcal C}(U)\simeq
 \bigoplus_{j\in C_s}T_j I_{\mathcal D}(U).
\end{equation}
In fact the right adjoint of $R$ takes the sum of all translates
with the equivariant structure permuting the summands via the
coherence isomorphisms of the action. An equivariant map into this
sum is uniquely determined by its projection at $j=0$, since
translating this projection gives all the other components.
The twist restricts to that of $\mathcal Z(\mathcal D)$ by the
curl formula~\eqref{eq:me-curl}.

By adjunction $I_{\mathcal D}(U)$ contains each $a\in A$ with
$f(a)=U$ once and no other simples. It follows from
\eqref{eq:me-neutral-induction} that for $U,V\in K$ the eigenvalues
of $\mathsf T_{U,V}$, counted with multiplicity, are
\begin{equation}\label{eq:me-neutral-spectrum}
 Q(a)\qquad
 \bigl((j,a)\in C_s\times A,\quad f(a)=U,\quad f(T_ja)=V\bigr).
\end{equation}
For $U=V=\mathbf1$ their number is the rank $|K|+s-1$ of
$\mathcal C$, by~\eqref{eq:me-projiso} and rigidity. The term
$j=0$ accounts for $|K|$ of these eigenvalues and each $j\ne0$
contributes at least the one indexed by the identity of $A$.
Consequently for every $j\ne0$ the homomorphism
$(f,fT_j):A\to K\times K$ has trivial kernel. It is an isomorphism
since the two groups have the same order.

Denote its inverse by $a_j$. Both $a_j(U,\mathbf1)$ and
$a_j(\mathbf1,V)$ have twist one, since $Q$ is trivial on
$\ker f$ and is $T_j$-invariant. Thus the contribution of
$j\ne0$ to the determinant is
\begin{equation}\label{eq:me-neutral-polar}
 Q(a_j(U,V))=B\bigl(a_j(U,\mathbf1),a_j(\mathbf1,V)\bigr),
 \qquad B(a,b)=\frac{Q(ab)}{Q(a)Q(b)} .
\end{equation}
This is a bicharacter in $U,V$, since
$B((u,\chi),(v,\psi))=\chi(v)\psi(u)$. For $j=0$ the product
is empty if $U\ne V$, and otherwise it is
$\prod_{\chi\in\widehat K}\chi(U)=1$ by pairing inverse
characters, as $|K|$ is odd. This proves the first assertion.

Assume now that all the regular determinants are one. For neutral
$X,Y$ the diagonal identity follows from the first assertion.
Since $C_s$ is abelian, \eqref{eq:me-projiso} implies that
$\delta_{\mathcal C}(X,Y)=1$ for distinct degrees.
Each component has dimension $|K|$ by \cite[Thm.~3.5.2]{EGNO},
so $s$ is odd and $d_{X_j}=d=\sqrt{|K|}$ for every $j\ne0$.
In particular $2j\ne0$ and $X_j^{\otimes2}\simeq X_{2j}^{\oplus d}$.
This proves the identity for mixed pairs. Finally, for $i\ne0$
one has
$\delta_{\mathcal C}(X_i,X_i)^d=\Delta_{\mathcal C}(X_i)=1$.
Hence for $X=X_i$ and $Y=X_j$ of nonzero degrees both sides of
\eqref{eq:me-det-rule} are one, including when $i=2j$.
The converse follows from Theorem~\ref{thm:me-square-intro},
part~\ref{it:me-diag}, with the trivial grading.
\end{proof}

\subsection{The least dimension in the nonpointed case}

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:me-minimum-63}
Consider complex integral fusion categories $\mathcal C$ of odd
Frobenius--Perron dimension, with the positive spherical structure,
such that $\Delta_{\mathcal C}(X)=1$ for every simple $X$ and
\eqref{eq:me-det-rule} fails for some pair of simple objects.
\begin{enumerate}
\item Among nonpointed categories the least possible dimension
is $63$. It remains $63$ if one also requires all the component
determinants of every faithful group grading of $\mathcal C$ to
be one.
\item Among pointed categories of cube-free dimension the least
possible dimension is $63$.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $F=C_7\rtimes C_3$, where a generator of $C_3$ acts by
multiplication by $2$ modulo $7$. Put
$\mathcal A=\operatorname{Vec}_{C_3}^{\alpha_3}$ with $\alpha_3$
as in~\eqref{eq:me-cocycle}. In Example~\ref{ex:me-nonpointed}
we used the normal subgroup of $F$ to choose the order of the
cyclic factor. Here we use the order of the complement.

First take $\mathcal C=\mathcal A\boxtimes\operatorname{Rep}(F)$.
This category is nonpointed since $F$ is nonabelian. Its dimension
is $3\cdot21=63$. By the same tensor product calculation as
in~\eqref{eq:me-nonpointed}, for every simple $U$ of
$\operatorname{Rep}(F)$ we have
$\Delta_{\mathcal C}(\delta_a\boxtimes U)
=\Delta_{\mathcal A}(\delta_a)^{21d_U}=1$,
since $\Delta_{\mathcal A}(\delta_a)^3=1$ by~\eqref{eq:q55-reg}.
Every faithful grading group is abelian by commutativity of the
Grothendieck ring. Thus the component determinants are all one by
\eqref{eq:me-component}. The rank of $\operatorname{Rep}(F)$ is
$3+(7-1)/3=5$. As in~\eqref{eq:me-nonpt-pair}, for
$X=\delta_1\boxtimes\mathbf1$ we get
\begin{equation}\label{eq:me-minimum-63}
 \delta_{\mathcal C}(X,X)=\zeta_3^5,\qquad
 \delta_{\mathcal C}(X,X^{\otimes2})=1
 \ne\zeta_3^{10}=\delta_{\mathcal C}(X,X)^{2d_X}.
\end{equation}

For the pointed example take $G=C_3\times F$ and inflate
$\alpha_3$ from the first factor to a cocycle $\omega$ on $G$.
As in Example~\ref{prop:q55-split}, the Frobenius--Schur exponent
of $\operatorname{Vec}_G^\omega$ is
$\operatorname{lcm}(9,21)=63$. Thus all the regular determinants
are one. Let $b$ generate the normal $C_7$ in $F$ and put $g=(1,b)$.
Then $o(g)=|C_G(g)|=21$. Since $\langle g\rangle$ contains
$C_3\times\{1_F\}$ and $[\omega]$ has order three, we have
$r_\omega(g)=3$. Hence $o(g)r_\omega(g)$ does not divide
$|C_G(g)|$, and Theorem~\ref{thm:me-class-intro} gives the failure
of~\eqref{eq:me-det-rule}.

An odd positive integer less than $63$ is one, a prime, a prime
square, a product of two distinct primes, $27$ or $45$. Indeed,
a product of four odd primes is at least $81$.
For three odd primes in increasing order, allowing repetitions,
the first two must both be $3$ since $3\cdot5^2>63$, and the
last must be $3$ or $5$. In the pointed cube-free case only $45$ requires a
further argument, by the coprimality test following~\eqref{eq:q55-reg}.
The numbers of Sylow $3$- and $5$-subgroups of a group of order
$45$ divide $5$ and $9$, respectively, and are one modulo $3$
and $5$, respectively. Both numbers are one. Thus the group is
the direct product of its two abelian Sylow subgroups, which proves
part~\textup{(ii)}.

Suppose now that $\mathcal C$ is nonpointed and its dimension is
less than $63$. Prime and odd prime-square dimensions are excluded
by \cite[Cor.~9.14.5 and Prop.~9.14.9]{EGNO}. If the dimension is a product
of distinct odd primes, Lemma~\ref{lem:me-two-primes} and
Proposition~\ref{prop:q55-braid} give the diagonal identity.
We show that in dimensions $27$ and $45$ the category satisfies
the hypotheses of Lemma~\ref{lem:me-neutral-rows}.

In dimension $27$ there is a faithful $C_3$-grading with neutral
component of dimension nine by \cite[Prop.~9.14.1]{EGNO}.
In dimension $45$ the proof of \cite[Thm.~9.15.9, pp.~319--320]{EGNO}
gives an extension or an equivariantization of a fusion category
$\mathcal D$ by $C_s$, where $s=3$ or $5$. In either case
$\operatorname{FPdim}(\mathcal D)=45/s$ and $\mathcal D$ is
integral. For extensions this follows by inclusion and
\cite[Thm.~3.5.2]{EGNO}. For equivariantizations, a simple object
over a simple $V$ of $\mathcal D$ has dimension
$[C_s:H]\dim(\rho)d_V$, where $H$ is the stabilizer of $V$ and $\rho$
is an irreducible projective representation of $H$ with the
prescribed factor set \cite[Rem.~4.15.8 and Prop.~4.15.9]{EGNO}.
Each $V$ occurs in this way, so $d_V$ is a rational algebraic
integer. Summing the squares over each orbit, using
$\sum_\rho\dim(\rho)^2=|H|$ for the twisted group algebra, gives
the stated dimension formula.

In dimension nine $\mathcal D$ is pointed by
\cite[Prop.~9.14.9]{EGNO}. In dimension $15$ it is pointed by
Lemma~\ref{lem:me-two-primes}, since $3\nmid4$ and $5\nmid2$.
Its group in the latter case is cyclic by the Sylow theorems.
An action of $C_3$ on $C_{15}$, or of $C_5$ on $C_9$ or $C_3^2$,
is trivial, since the respective automorphism groups have orders
$8$, $6$ and $48$. Thus in an equivariantization every stabilizer
is cyclic of order $s$. Its irreducible projective representations
are one-dimensional, so $\mathcal C$ would be pointed.

It remains to consider a faithful cyclic grading with pointed
neutral component of dimension $15$ or nine. As in the proof of
Lemma~\ref{lem:me-two-primes}, the neutral invertibles act
transitively on the simples of each component. If a component
has $t$ simple objects of common dimension $d$, then $td^2$
is the dimension of the neutral component. If $td^2=15$, integrality forces $d=1$ in
every component, contrary to our hypothesis. Thus $td^2=9$ and
the group of neutral invertibles is abelian. An invertible
in a nonzero degree would yield invertibles in every degree by
taking powers, since $s$ is prime. By transitivity this would
again imply pointedness. Hence in every nonzero degree we have
$d=3$ and $t=1$. Lemma~\ref{lem:me-neutral-rows} now gives the
diagonal identity whenever all the regular determinants are one,
completing the proof of part~\textup{(i)}.
\end{proof}

\Needspace{10\baselineskip}
\section*{Acknowledgments}
The author used ChatGPT (OpenAI) in developing and checking various results and examples. 
It was also used in checking references and revising the exposition.

\end{document}